\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact two-dimensional range LIS lengths in almost-linear time},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\lid}{\operatorname{bits}}

\newcommand{\soft}{\widetilde O}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\ind}[1]{\mathbf{1}[#1]}

\title{Exact two-dimensional range LIS lengths\\in almost-linear time}
\author{}
\date{\vspace{-1.5em}December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a permutation of length $n$ and $n$ closed rectangles in the
index--value plane, we compute all longest increasing subsequence
lengths in deterministic $n^{1+o(1)}$ total time and
$O(n\log^3 n)$ words. This is independent of the sum of the lengths. A static index with
$n^{1+o(1)}$ construction time and space answers a rectangle
in $O(\log^* n)$ worst-case time. Allowing $O_\delta(n^{1+\delta})$
preprocessing for any fixed $\delta>0$ gives constant query time.
Both indexes can also report an attaining chain in time additive
in its length.
At a vertical cut we share strings of score increments across many
endpoints. A block of competing splits wins on an interval of rows.
A winner from its last such row directs searches on earlier rows.
Grouping a decreasing number of tree levels at a time balances
the cost of finding these witnesses against the cost of using them.
For the fastest queries, two integer sums identify an entire vector
of partial ranks for simultaneous comparisons. Lean proofs cover
fixed word RAM programs, including preprocessing, memory usage
and recovery after each query.
\end{abstract}

\section{Introduction}
On an increasing permutation, $n$ full-grid queries ask for $n$
numbers but listing the chains takes $n^2$ entries. Can we avoid
paying for the intermediate lengths too, for arbitrary permutations
and arbitrary overlap?

Let $A[1..n]$ be a permutation of $1,\ldots,n$. A query
$q=[l,r]\times[a,b]$ has integer endpoints with
$1\le l\le r\le n$ and $1\le a\le b\le n$. We seek the largest $s$
for which there exist
\[
 l\le i_1<\dots<i_s\le r,\qquad
 a\le A[i_1]<\dots<A[i_s]\le b.
\]
The empty chain is allowed. Write $\lid(z)=1+\floor{\log_2(z+1)}$ and put
\[
 H=\lid(n),\qquad L=\lid(H),\qquad J=\lid(L).
\]

\begin{theorem}\label{thm:batch}
One deterministic word RAM program answers any list of up to $n$
queries in order, including all preprocessing, in
\[
 O\!\left(n\log^8 n\,2^{\sqrt{2\log_2 n}}\right)
       =n^{1+o(1)}
\]
time and at most as many words up to a constant factor.
An offline version achieves the same time bound with
$O(n\log^3 n)$ peak words.
\end{theorem}

\begin{theorem}\label{thm:static}
There are deterministic static indexes with the following bounds.
Construction uses the permutation alone and includes all workspace.
Any number of queries may be issued adaptively.
\[
\begin{array}{lll}
\text{Index}&\text{Construction time and peak words}
                  &\text{Worst-case time per query}\\
\text{Uniform}& n^{1+o(1)}&O(\log^* n)\\
\text{For fixed integer } d\ge1&
 O_d(n^{1+1/d})&O_d(1)
\end{array}
\]
In the second row the programs and constants may depend on $d$.
\end{theorem}

The batch guarantee includes the empty input. Its factor above linear
grows more slowly than any positive power of $n$. For instance
the total is $O(n^{5/4})$. The program is independent of which
power estimate we use. The same uniformity holds for the first
row of Theorem~\ref{thm:static}. For fixed $\delta>0$, taking
$d=\ceil{1/\delta}$ in the second row gives the tradeoff in the
abstract. A separate reporting version in Section~\ref{sec:report}
achieves both rows with $O(1+\ell)$ extra query time for an
answer of length $\ell$.

We also give intermediate tradeoffs with smaller explicit construction
bounds. In particular the batch construction itself answers
independent queries in $O(H^4\,2^{\floor{\sqrt{2H}}})$ time each. The large constants throughout
reflect an emphasis on asymptotic bounds and verification.

\head{Model}
The input contains the size, query count, permutation and four words
per rectangle. In the static version the initial count is zero.
A later query supplies just four words and returns one.
The optional reporting program also emits a sequence of values. There is no
randomness, advice or table supplied with the program. Words are
unsigned with $2(K+cH+4)$ bits, with $c=2$ or $104$ and a fixed
program-dependent constant $K$. Unit operations include word reads and writes, branching, comparisons,
addition, truncated subtraction, multiplication, integer division and
remainder. The bounds are worst-case, including all storage reserved
for a question and its rollback. Section~\ref{sec:machine} specifies
the implementation and its accounting.

\subsection{Comparison with previous work}
Write $\ell$ for a query's answer, $T$ for the sum of the answers,
and $\soft$ for suppression of logarithmic factors. Table~\ref{tab:prior}
uses $n$ queries. The first two results produce actual chains.

\begin{table}[ht]
\centering\small
\caption{Total time on $n$ rectangles, including preprocessing.
$T$ can reach $n^2$.}\label{tab:prior}
\begin{tabular}{@{}lll@{}}
\toprule
Method & Task and guarantee & Total time\\
\midrule
Karthik C.~S. and Rahul~\cite[Thm.~1]{KR} &
 Reporting, high probability & $\soft(n^{3/2})+O(T)$\\
di Gravina and Di Gregorio~\cite[Thm.~2.1]{DG} &
 Reporting, deterministic & $O((n+T)H^3)$\\
Their Theorem~5.2, specialized &
 Length, deterministic & $\soft(n^{3/2})$\\
Theorem~\ref{thm:batch} & Length, deterministic & $n^{1+o(1)}$\\
Proposition~\ref{prop:report} & Reporting, deterministic & $n^{1+o(1)}+O(T)$\\
\bottomrule
\end{tabular}
\end{table}

Karthik C.~S. and Rahul give an offline reporting bound with high
probability for both time and correctness. Their conditional lower
bound in Theorem~3 concerns \emph{colored} chains, all of whose points
must have the same color. The choice of the best color is absent here.
The November 2026 preprint of di Gravina and Di Gregorio gives an
index with $O(nH^3)$ construction and $O((1+\ell)H^3)$ reporting
time. Its frontier construction in Section~2 searches for endpoints
at all intermediate lengths before traceback. Omitting traceback alone
leaves length-dependent work. Their weighted colored algorithm in
Section~5.2 gives a separate deterministic $\soft(n\sqrt{Q}+Q)$
score bound for $Q$ queries. Use one color and weight one. For
$Q=n$ and $n>\lceil\sqrt n\rceil$, their heavy-color construction
also works with unknown endpoints, using $\soft(n^{3/2})$
preprocessing and $\soft(\sqrt n)$ time per question.

Index intervals with no value filter are a different problem.
For instance, Gawrychowski, Gorbachev and Kociumaka~\cite[Lemma~B.14]{GGK}
give $O(nH^2)$ preprocessing and $O(H)$ length queries in one dimension.
Their Theorem~1.3 gives reporting tradeoffs. Korogi~\cite[Thm.~1.1]{Ko}
achieves $O(nH^2)$ preprocessing and $O(H)$ score queries even with
positive weights, assuming constant-time exact weight operations.
Koo and Moschetti~\cite[Cor.~8]{KM} obtain the same times through
weighted red--blue interval queries. We use a single-crossing
principle related to Korogi's. Our first-letter profiles build on
the sweep in Sections~3--4 of the dynamic LIS manuscript~\cite{Dynamic}.

The point-location methods for alignment oracles of
Charalampopoulos, Gawrychowski, Mozes and Weimann~\cite{CGMW}
motivate our use of ordered sites and witnesses. Their size parameter
is the product of the string lengths. Theorem~1.1 of Mozes and
Prigan~\cite{MP} likewise measures a planar distance oracle in the
number of graph vertices. A direct alignment grid of the permutation
against $1,\ldots,n$ has $\Theta(n^2)$ vertices despite having just
$n$ matches. Our construction works with the changes at those matches.

\subsection{Idea of the construction}
Cut the index interval into two pieces. Every chain crosses at some
value $t$. We could try all splits by adding two scores, one for a
left chain ending at most at $t$ and one for a right chain starting
above $t$. This is an entry of a max-plus matrix product. Both the row
and the column of the product are specified by \emph{two} endpoints.

We store changes of the left score on a tree of aligned value intervals.
After subtracting its initial value on such an interval, the same
function can be used for many choices of left endpoints. For each
distinct function at that place, we build a search structure called
a \emph{guide}. Its purpose is to find the best split against any
right endpoint pair. Right scores are also stored by their changes.

The principal difficulty is to construct guides without enumerating
either all the right profiles or all their interactions with the left
profiles. A block of splits is active on a row if it wins for at least
one right value bound on that row. We show how to find its first
and last active rows using two smaller guides. A winner at the last
row then directs searches throughout that interval. In one descent
we reduce many blocks to at most two possibilities. Reducing to two
at \emph{every} binary level would be too expensive. We instead
take groups of levels and use a decreasing group size to pay for
the more expensive searches higher in the tree.

For very fast queries we combine many direction tests. Their
outcomes form a monotone Boolean sequence. We compare partial
ranks in parallel by a table lookup, repeating on a smaller
list if two ranks collide. In general the table of all possible
rank vectors would be far too large. Here two query vectors can
exchange order at most once. Their sums and first moments suffice
to distinguish them.

Sections~\ref{sec:profiles}--\ref{sec:bill} prove the batch
bound and give the first set of static tradeoffs.
Section~\ref{sec:fast} accelerates individual comparisons.
Sections~\ref{sec:blocks}--\ref{sec:moments} develop the simultaneous
search for Theorem~\ref{thm:static}. The word implementation and the
Lean theorems follow in Sections~\ref{sec:machine} and~\ref{sec:lean}.
Sections~\ref{sec:report} and~\ref{sec:slabs} give the reporting
and reduced-space variants, respectively.

\section{Profiles and a persistent sweep}\label{sec:profiles}
For now count ordinary arithmetic, pair construction and access, and a
lookup or insertion in an exact dictionary as elementary operations.
A reference to an immutable object takes one word. We account for the
dictionary implementation in the final bounds.

For a word $W$ of positive integers, let $S_W(a,t)$ be the length of
a longest strictly increasing subsequence with letters in $(a,t]$.
This is zero for $t\le a$. For fixed $a$ call this function of the cap
$t$ a \emph{profile}. It is nondecreasing, with all jumps in
$\{0,1\}$. Raising the floor $a$ by one can remove at most one member
of any chain. These facts use unit contributions and strict increase.

\subsection{Comparing profiles with a common suffix}
Call an integer-valued function a \emph{valley} on an integer interval
if each sublevel set is an interval, allowing the empty set.
Equivalently, at three ordered arguments its middle value is at most
the maximum of the other two. In particular, a strict increase cannot
be followed later by a strict decrease. Indeed, over the portion
starting just before the increase and ending just after the decrease,
the maximum would exceed both endpoint values.

\begin{lemma}\label{lem:valley}
For any words $U,W$ and floors $a,b$, the difference
\[
 S_{UW}(a,t)-S_W(b,t)
\]
is a valley on $t\ge\max(a,b)$. If $a\ge b$, it is nondecreasing there.
\end{lemma}

\begin{proof}
Start with $W$ empty and append its letters one by one. Initially the
difference is nondecreasing. Appending $z$ above a profile's floor
changes that profile $f$ by
\[
 f'(t)=
 \begin{cases}
 f(t),&t<z,\\
 \max\{f(t),1+f(z-1)\},&t\ge z .
 \end{cases}
\]
A chain using the new last letter has the indicated best length.
Appending a letter at or below the floor has no effect.

Write $f,g$ for the current first and second profiles. For any integer
$c$ consider the set $I=\{t:f(t)\le g(t)+c\}$ in the claimed domain.
We will preserve intervals, and in the case $a\ge b$ preserve initial
intervals. If $z>\max(a,b)$, both profiles change by the rule. Put
$A=1+f(z-1)$ and $B=1+g(z-1)$. Below $z$ the set is unchanged.
\begin{itemize}
\item If $z-1\in I$ then $A\le B+c$. At $t\ge z$ the new condition
is membership in $I$ or $f(t)\le B+c$. The added initial interval
of the tail joins $I$ at $z-1$.
\item If $z-1\notin I$ then $A>B+c$. At $t\ge z$ we now need both
membership in $I$ and $g(t)+c\ge A$. Thus only a suffix of the old
tail can remain. The old interval could not have points on both sides
of $z-1$. An old initial interval has no points at all in this tail.
\end{itemize}
When just $f$ changes we have $a<z\le b$. Throughout the domain we
intersect $I$ with the suffix $g(t)+c\ge 1+f(z-1)$. When just $g$
changes we have $b<z\le a$ and take the union of the old initial
interval with $f(t)\le 1+g(z-1)+c$, another initial interval.
This proves both assertions for every $c$.
\end{proof}

We will compare right profiles even at caps below their floors.
Use the continuation
\begin{equation}\label{eq:pad}
 G_W(a,t)=\min(a,t)+S_W(a,t).
\end{equation}
It agrees with $t$ through the floor, then continues with the ordinary
jumps. In particular $G_W(a,t)\le t$. Increasing $a$ by one increases
each entry by zero or one, by the single-letter loss bound above.

\begin{corollary}\label{cor:padded}
The difference $G_{UW}(a,t)-G_W(b,t)$ is a valley on \emph{all} caps
$t\ge 0$, and is nondecreasing if $a\ge b$.
\end{corollary}
\begin{proof}
Above both floors, use Lemma~\ref{lem:valley} and a constant shift.
For $a\ge b$ the first function has unit jumps up to $a$, so the
difference is nondecreasing there too. For $a<b$ the second has unit
jumps up to $b$, so the difference is nonincreasing up to $b$.
This initial portion followed by a valley at the common endpoint
is a valley.
\end{proof}

\subsection{First letters and splicing}
Set $N=2^H$, so $n+1<N\le 2(n+1)$. Use complete binary trees over
the same $N$ possible keys. For an occurrence $z$ with suffix $V$
strictly after it, the best score starting at that occurrence, also
allowing the empty chain, is
\begin{equation}\label{eq:start}
 E_{z,V}(t)=
 \begin{cases}
 0,&t<z,\\
 1+S_V(z,t),&t\ge z.
 \end{cases}
\end{equation}
For a band $(p,q]$ of first letters let $F_{W,p,q}$ be the pointwise
maximum of these functions for starts in the band, with zero included.
Only the first letter must be in the band. This envelope too has
jumps of zero or one. In particular $F_{W,a,N}(t)=S_W(a,t)$.

\begin{lemma}\label{lem:splice}
For two consecutive bands in a word, let $f$ be the lower band's
envelope and $g$ the higher one's. The caps where $g>f$ form a suffix.
\end{lemma}
\begin{proof}
First consider two starts $z<z'$. The higher start cannot win below
$z'$. If the lower start occurs earlier, its position can precede
every chain from the higher start. Otherwise the suffix after $z'$
has the suffix after $z$ as a suffix. On the common domain the two
scores both include one for the start. Lemma~\ref{lem:valley} with
higher floor $z'$ for the longer suffix shows that the higher score
minus the lower is nondecreasing there. For bands, fix a higher start
attaining a strict victory. It continues to beat each lower start
and zero at all later caps.
\end{proof}

A \emph{jump tree} stores the increments
$\Delta f(t)=f(t)-f(t-1)$, $1\le t\le N$.
Each internal node stores the sum of its leaves, its \emph{mass}.
At a node for $(s,s+2^d]$ the tree represents exactly the normalized
profile $f(t)-f(s)$ there. We assign identical trees identical
handles by interning ordered pairs, including the mass as a field.
All-zero and all-one trees can share the same child twice.
Reading a prefix sum, changing a single jump and replacing a prefix
of jumps by ones each cost $O(H+1)$, copying just the affected path
and reusing any whole subtrees.

To splice $f$ and $g$ into $\max(f,g)$, descend with the lead
$\delta=f(s)-g(s)\ge0$ at the start of the current interval.
At the root $\delta=0$. If the mass of $g$ is at most the mass of
$f$ plus $\delta$, the higher band fails to win at the end and hence
throughout. Return the first tree. Otherwise at a leaf store the
winning second jump minus $\delta$. At an internal node let $a,b$
be the two left masses.
\begin{itemize}
\item For $b>\delta+a$, splice the left children with lead
$\delta$ and take the right child of $g$.
\item For $b\le\delta+a$, take the left child of $f$ and splice
the right children with lead $\delta+a-b$.
\end{itemize}
Lemma~\ref{lem:splice} justifies the unchanged child in each case.
At the crossing leaf the lead adjustment gives the increment over
the previous maximum. This proves the rule by induction and bounds
the time and the number of new nodes by $O(H+1)$.

\subsection{Building a history}\label{sec:history}
Keep an outer tree indexed by first letter, with the envelope for its
interval of possible starts at each node. In the empty version all
intervals of a given height share one node. To gather the envelope
above a floor, follow its boundary path and splice the selected whole
subtrees in value order. To prepend $z$ to a word $W$, gather above
$z$, add the jump at $z$ in~\eqref{eq:start} and replace that leaf.
Rebuild the ancestors by splicing. The old positions retain all their
old continuations. Thus the invariant follows by induction. Save every
version, sharing all untouched nodes. We call this sequence of
versions a \emph{history}.

An \emph{absolute label} consists of the location $(s,d)$ of a jump
subtree and its handle. In particular it carries no score offset or
version number. We only charge positive-mass labels. The descendants
of a newly linked subtree that were copied from an older tree retain
their locations. Interning a subtree at one location cannot by itself
pay for all its other locations, which is why the alignment in the
splice matters.

\begin{lemma}\label{lem:history}
A history of $D$ letters takes $O((D+1)(H+2)^2)$ elementary operations
and at most this many positive absolute labels, including all their
positive descendants. It has $O((D+1)(H+2))$ distinct outer nodes.
Any one version and floor give an ordinary or continued profile in
$O((H+2)^2)$ operations.
\end{lemma}
\begin{proof}
Each insertion rebuilds one outer path, with $O(H+1)$ splices in
total including the gather. A splice or a single-jump update creates
at most one new label per height and reuses all other positive labels
at their old locations. The empty version needs only one zero tree
per height. Retrieving a saved root can use a binary array or a
previously evaluated suffix call as in Section~\ref{sec:machine}.
Gathering takes $O((H+2)^2)$ work and the optional prefix of ones
costs another $O(H+1)$. Counting the labels in such a continuation
separately, we exempt the constant all-one subtrees as well.
\end{proof}

\section{What must cross a cut}\label{sec:cuts}
Write a query as $(l_0,r]\times(a_0,b]$, with $l_0=l-1$ and
$a_0=a-1$. A second complete binary tree covers the $N$ index
positions. A node $(s,s+w]$ uses cut
\[
 X=\min(n,s+\ceil{w/2}).
\]
Clamp its ends to $P=\min(n,s)$ and $R=\min(n,s+w)$. Store a left
history from $X$ back to $P+1$ and a right history from $X+1$ up to
$R$, reversing both orders on the right. More explicitly, the left
version for $l_0$ represents $U=A[l_0+1..X]$. The right version
with row number $x\in[0,N)$ represents the word $V_x$ obtained by
reversing $A[X+1..\min(R,X+x)]$ and replacing each letter $z$ by
$N+1-z$. Thus $V_{x'}$ is a word prepended to $V_x$ whenever $x'\ge x$.
All intervals of coordinates below contain integers only.

From the index root descend until $l_0<X\le r$. If $r<X$, go left.
If $X\le l_0$, go right. The query interval stays inside the chosen
node and at a singleton the test succeeds. Descent uses the true
unclamped midpoints to name the two children. Preprocess all nodes,
including singletons and empty padded nodes. At any one depth,
$\sum(R-P)=n$. Counting one extra unit per node, the sum over the
tree is $O(nH)$.

For the selected cut use $x=r-X$ and $y=N-b$. At a split value $t$
a right chain in $(t,b]$ corresponds bijectively, by reflection, to
one in $(y,N-t]$. Consequently the answer is
\begin{equation}\label{eq:split}
 \max_{a_0\le t\le b}
     \bigl(S_U(a_0,t)+S_{V_x}(y,N-t)\bigr).
\end{equation}
For one direction concatenate the chains. For the other take the
last left value in an optimal chain, or $a_0$ when its left part is
empty. This also handles a query ending at the cut.

\subsection{Grouping eligible starts}
We want to use only left profiles prepared in advance. In the outer
tree for $U$, follow the path to $a_0+1$. The right siblings on left
turns, together with the final leaf, partition $(a_0,N]$. Group
consecutive runs of $u\ge1$ decisions, allowing a shorter last run
and including the leaf in that run. The selected first letters within
one run form a band, possibly empty. In fact the accumulated siblings
fill the interval from just above the current node to the initial
upper endpoint of the run. The last leaf extends the band by one.
There are at most $1+\floor{H/u}$ groups.

For each distinct outer node, explore all paths of up to $u$ levels
below it. Start with a zero accumulator. On a left turn, splice in
the right sibling below the accumulated band. On a right turn keep
the accumulator. At a leaf splice in the leaf and finish. At an
internal node reached after $u$ decisions finish with the accumulator.
Prepare a guide for each finished envelope. A query repeats just
the selected path, resetting at the end of each run. The calls to
obtain guides are now exact dictionary hits.

For $D=R-P$ the two histories and this branching on the left cost
\begin{equation}\label{eq:labels}
 O\!\left((D+1)(H+2)^2 2^u\right)
\end{equation}
elementary operations and positive absolute labels before constructing
the guides. Indeed, Lemma~\ref{lem:history} bounds the number of
outer nodes. Visit the roots of the saved versions and traverse each
node's children just once using a dictionary. From a visited node
the exploration has fewer than $2^{u+1}$ vertices, each paying for
at most one splice. The additional labels from a splice lie on one
path in the jump tree. A zero subtree needs no guide. At a query
we can afford $O((H+2)^2)$ work outside the group lookups, even if
each of the selected splices is charged again.

\subsection{One unrestricted set of sites}
Take the maximum in~\eqref{eq:split} separately for every group,
using its envelope $f=F_{U,p,q}$ in place of $S_U(a_0,\cdot)$.
This is exact because every nonempty left chain has a first letter.
We have $p\ge a_0$. Write $g_{x,y}(v)=G_{V_x}(y,v)$, including for
artificial columns $0\le y\le N$. For sites $t=1,\ldots,N$ use
\begin{equation}\label{eq:contest}
 P_{x,y}(t)=f(t)+N\ind{\Delta f(t)=1}+g_{x,y}(N-t).
\end{equation}
On any consecutive set of sites the \emph{winner} is the smallest
site maximizing this score. The formula has the same domain for
every query.

\begin{lemma}\label{lem:decode}
If $M$ is the winning score over all sites, the answer for this
group, allowing an empty left chain, is
\[
 \max\{g_{x,y}(N-a_0)-y,\ M-N-y\}.
\]
The second difference may be truncated at zero.
\end{lemma}
\begin{proof}
The first term is the right-only answer. For $t\le a_0$, $f(t)=0$
and the bonus is absent, so $P_{x,y}(t)\le N$. For $a_0<t\le b$
the decoded score at $t$ is at most the legal score there. For
$t>b$ we have $g_{x,y}(N-t)=N-t$ and $f(t)-f(b)\le t-b$.
The decoded score then cannot exceed $f(b)$.

Conversely, a legal split with zero left score is covered by the
first term. If its left score is positive, move back to the last
positive jump on or before it. The new split is above $a_0$ with
the same left score, no smaller right score and the full bonus.
Its decoded score attains at least the value of the original split.
\end{proof}

A guide for $(s,s+2^d]$ can use $f(t)-f(s)$
in~\eqref{eq:contest}. The winning site is unchanged. Thus two
profiles with the same absolute label at this cut share the entire
guide, including the guides for all their children. A score comparison
uses two left prefix reads and one right prefix read per site.
At zero mass the smallest site wins since the right contribution
is nonincreasing. A singleton simply returns itself.

\subsection{Example}\label{sec:example}
Take the permutation
\[
 (3,4,11,12,\ 1,5,8,9\mid 10,7,2,6)
\]
and the rectangle $[5,11]\times[1,8]$. Here $H=4$, $N=16$ and
the first index cut is $X=8$. For a left chain required to start
with $1$, the envelope has jumps at $1,5,8,9$. The right word before
reflection is $(10,7,2)$. At legal split $5$ the left length is two
and the right length is one. Split $8$ ties it with three on the
left. The bonus and continuation also give the same decoded value
at $9$, where the extra left unit cancels the unit lost on the right.
Site $5$ wins. The rectangle has answer three, attained for instance
by $(1,5,7)$. Starting at another left letter cannot improve the score
since the initial $1$ could precede it.

\begin{table}[ht]
\centering\small
\caption{Winning sites for the first-letter group $\{1\}$ in
Section~\ref{sec:example}. The columns show the cap $b=N-y$, so
$y$ increases from right to left.}\label{tab:example}
\begin{tabular}{@{}crrrrr@{}}
\toprule
Row $x$ & $0\le b\le4$ & $5\le b\le6$ & $b=7$ & $b=8$ & $9\le b\le16$\\
\midrule
$0,1$ & 1 & 5 & 5 & 8 & 9\\
$2$ & 1 & 5 & 5 & 5 & 9\\
$3$ & 1 & 1 & 5 & 5 & 9\\
$4,\ldots,15$ & 1 & 1 & 1 & 1 & 9\\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:example}, sites $5$ through $8$ win somewhere in
rows $0$ through $3$. Site $8$ alone disappears sooner. We next
prove that the rows where a block wins somewhere always form an
interval, and show how to use a witness from the last such row.

\section{Finding and using the last active row}\label{sec:active}
Fix a nonempty interval $I$ of sites in one left profile and write
$w(x,y)$ for its winner. Every activity test below is relative to this
same $I$, even when the block tested is a strict subinterval.

\begin{lemma}\label{lem:drift}
The winner is nonincreasing in both $x$ and $y$. Suppose $i<j<k$
are in $I$ and at some $(x,y)$
\begin{equation}\label{eq:lost}
 P_{x,y}(j)\le P_{x,y}(i),\qquad P_{x,y}(j)<P_{x,y}(k).
\end{equation}
Then $j$ cannot win at any $(x',y')$ with $x'\ge x$, even with
$y'<y$.
\end{lemma}
\begin{proof}
Let $x'\ge x$ and set
\[
 D(v)=g_{x',y'}(v)-g_{x,y}(v).
\]
By Corollary~\ref{cor:padded} this is a valley. The change of score
at site $t$ is $D(N-t)$. If $y'\ge y$, $D$ is nondecreasing, so every
smaller site gains at least as much as every larger one. A tie goes
to the smaller site, proving the monotonicity.

For arbitrary $y'$, to overcome~\eqref{eq:lost} the site $j$ needs
to beat $i$ strictly and at least tie $k$. It would have to gain
strictly more than both of them. This is impossible by the valley
inequality at $N-k<N-j<N-i$.
\end{proof}

\begin{lemma}\label{lem:skip}
If $w(x,y+1)<j<w(x,y)$, then $j$ never wins in row $x$ or any later
row, in any column.
\end{lemma}
\begin{proof}
Write $i=w(x,y+1)$, $k=w(x,y)$. In column $y$ the score at $k$
strictly exceeds the one at $j$. If $i$ already ties or beats $j$,
apply Lemma~\ref{lem:drift}. Otherwise $i$ trails $j$ by at least
one. Passing to $y+1$ can increase any score by zero or one, by
\eqref{eq:pad}. Since $i$ takes the lead, $j$ could not have gained.
So $k$ still strictly beats $j$ and now $i$ ties or beats $j$.
Apply Lemma~\ref{lem:drift} in column $y+1$.
\end{proof}

\begin{proposition}[Activity interval]\label{prop:active}
For any block $B=[a,c]\subseteq I$, the rows $x$ where some $w(x,y)$
lies in $B$ form a possibly empty interval. Both endpoints can be
found with $O((H+2)^2)$ probes of $w$.
\end{proposition}
\begin{proof}
First find by bisection the first row $e$ with $w(e,N)\le c$, using
$N$ if there is none. No earlier row can be active. At each
$x\ge e$ with $x<N$, find by bisection the first $y$ with
$w(x,y)\le c$. There is such a column, possibly $N$. The block is
active exactly if $w(x,y)\ge a$.

If this test fails at $y=0$, monotonicity rules out all later rows.
If it fails at $y>0$, the consecutive winners at $y-1,y$ pass over
every site of $B$. Lemma~\ref{lem:skip} rules out all later rows
again. Thus we can bisect starting at $e$ for the first failed row
$f$, using $N$ if none fails. The interval is $[e,f)$ and may have
$e=f$. There are $O(H+2)$ row tests and each uses $O(H+2)$ probes.
\end{proof}

For $e<f$, run the column search on row $x'=f-1$. Store its winner
$t$ and the jump tree for $g'=g_{x',y'}$, where $y'$ is the column
found. This pair is the block's \emph{witness}. The row and column
are needed only when building it. A query at an active row satisfies
$x\le x'$. No ordering of $y$ and $y'$ is required.

\begin{lemma}[Direction test]\label{lem:aim}
Put $v_0=N-t$ and $g=g_{x,y}$. Compare the jumps of $g'$ and $g$
at $v_0+1,\ldots,N$, in this order. If the first differing jump of
$g'$ is smaller, then $w(x,y)\le t$. In all other cases, including
equality throughout, $w(x,y)\ge t$.
\end{lemma}
\begin{proof}
The difference $D=g'-g$ is a valley. In the first case there is
a $v>v_0$ with $D(v)<D(v_0)$. Every $z\le v_0$ must have
$D(z)\ge D(v_0)$, since otherwise the sublevel property would fail
at $v_0$. Hence every site to the right of $t$ gained at least as
much as $t$ going from the query to the witness. None beat $t$
at the witness and therefore none beats $t$ at the query.

In the other case $D(z)\ge D(v_0)$ for all $z\ge v_0$. Indeed, a
first increase cannot be followed by a decrease. Now every smaller
site gained at least as much as $t$, and every such site lost to
$t$ \emph{strictly} at the witness. The strict loss persists at
the query. This proves the test with the prescribed tie rule.
\end{proof}

The comparison takes $O(H+1)$ operations. Visit the clipped suffix
of two aligned trees in left-to-right order. Skip intervals outside
it and pairs of equal handles. If the search reaches unequal leaves,
return their order immediately. Every node opened is on the path
containing the initial boundary or on the path to the first mismatch.
Indeed a full interval with different handles has a mismatch in
it. The two paths and their children give the claimed cost. Exact
interning is used here, so equal masses alone never justify skipping.

In Table~\ref{tab:example} a witness for $[5,8]$ is $t=5$ at row
$3$ and $b=8$. Its continued right profile has jumps at $1,\ldots,8$
and $10$. For row $2$ and $b=4$ the new profile has a jump at $12$
while the witness does not. This is the first comparison after
$N-t=11$. It directs the search to sites at most $5$, and the winner
is $1$. For row $2$ and $b=9$ the suffixes are equal, and the
winner is $9$.

\section{Guides for a group of levels}\label{sec:guide}

A \emph{solver} for a site interval returns its winning site for a
supplied row and continued right profile. Access to the normalized
left tree of an enclosing interval suffices for all comparisons.
Subtracting a constant from the left scores does not affect either
jumps inside the interval or winners. In particular there is no need
to reconstruct the left prefix that precedes a subproblem.

\subsection{Structure and lookup}
At a positive nonsingleton label with interval $I$, fix a stride
$h\ge1$. Form a guide by bisecting $I$ recursively for $h$ levels,
stopping early at a singleton or zero subtree. For \emph{every} node
of this guide store its activity interval in the contest on $I$.
Every terminal has a link to its own solver. A terminal active on at
least one row also gets its witness from that contest on $I$.

Here is the search within a guide. Maintain a current node and one
pending solver. Initially the node is the guide root, and the pending
solver always returns the first site of $I$.
\begin{enumerate}
\item At an internal node, if the left child is inactive on the
query row $x$, descend right, keeping the pending solver.
\item Otherwise, find the rightmost active terminal of the left
child. For this purpose, within the left child repeatedly take the
right child when active and the left one otherwise. Apply
Lemma~\ref{lem:aim} to the terminal's witness.
\item On the outcome $w(x,y)\le t$ descend left, keeping the
pending solver. On the other outcome $w(x,y)\ge t$ descend right,
replacing the pending solver by the one at that rightmost active
terminal.
\item At the final terminal, run its solver and the pending solver.
Compare their two sites by~\eqref{eq:contest}, preferring the
smaller site on a tie.
\end{enumerate}
The first three steps are repeated until a terminal is reached.
The outcome when the winner is exactly $t$ is whichever one the
direction test returns.

\begin{lemma}\label{lem:two}
The search returns the winner on $I$. It makes two solver calls
below the group, counting the constant initial alternative as a
call if retained. Its other work is $O((h+1)(h+H+2))$.
\end{lemma}
\begin{proof}
The pending solver returns a site at or before the start of the
current interval. The winner is this site or belongs to the current
interval. These assertions initially hold. An inactive child cannot
contain the winner. In the leftward case the witness belongs to the
left child and no site in the right child is needed. In the
rightward case any earlier pending site can be discarded, with
equality at $t$ covered by the new pending terminal. Every terminal
strictly after that terminal within the left child is inactive.
Every terminal before it ends before $t$. Thus the only possible
winner remaining in the left child is in the new pending terminal.
If a global winner lies in a subinterval it wins there too, including
the tie rule. This proves the invariant. It also explains why the
walk is allowed to reach an inactive node.

At termination the winner is among the two returned sites, so the
comparison is exact. Finding the rightmost active terminal costs at
most $h$ descents, since a parent is active exactly when at least one
child is active. There are at most $h$ turns and each direction test
takes $O(H+1)$ operations. The final score comparison costs $O(H+1)$.
\end{proof}

\subsection{Construction without an oracle}\label{sec:construct}
Construct the solver for a positive nonsingleton by first constructing
both immediate child solvers. Keep child links for later traversal.
A \emph{probe} for any row and column builds the continued right
profile from its history, asks the two immediate children and compares
their answers using the current label's left tree. By induction the
child answers are exact, so the resulting winner is the one for $I$.
No guide at $I$ or above it is needed by a probe.

Traverse the existing child links for the prescribed stride, stopping
also at trivial solvers. At each visited node run the searches in
Proposition~\ref{prop:active} with this same probe. At a nonempty
terminal activity interval also find and store the witness. The
right tree for a witness can be rebuilt with one additional profile
lookup. The number of guide nodes is less than $2^{h+1}$. Thus the
cost per new guide, apart from constructing the two children, is
\begin{equation}\label{eq:build}
 O\!\left(2^h(H+2)^2\big((H+2)^2+Q_{\rm child}\big)\right),
\end{equation}
where $Q_{\rm child}$ bounds a lookup in either child with the right
profile already supplied. This includes searches for blocks that
never win, the extra column search, all right profiles, and a second
evaluation of an activity interval if needed. Selecting the stride
by scanning through the height groups takes $O(H+2)$ work and fits
the bound.

For one cut, use a dictionary keyed by the absolute label, with the
right history and tuning fixed. The recursive construction is acyclic
because immediate children have smaller height. A call on an existing
key returns the stored result. All finished envelopes from the
first-letter groups are actually processed before any question is
asked. The upper bound~\eqref{eq:labels} counts the labels that might
be needed, and requires no advance enumeration of the argument pairs
to which probes will be applied.

\subsection{Decreasing strides}
Put $R_H=H+2$. Choose an integer $m\ge1$ and let
\[
 k=\floor{H/m}+\floor{m/2}+1.
\]
Use groups of heights of sizes $k,k-1,k-2,\ldots$, starting at
height $1$ and stopping when they cover height $H$. For all our
choices $k\le H+1$. Group $j$ is numbered from zero and prescribes
stride $h=k-j$ for \emph{each} height in it. For example, with
$H=10$ and $m=5$ we get $k=5$. Heights $1$ to $5$ have stride $5$,
heights $6$ to $9$ have stride $4$, and height $10$ has stride $3$.
The descent from $10$ goes to $7$ unless it stops earlier.

At most $m$ groups suffice. Indeed
\[
 H < m(\floor{H/m}+1)
 \le m(2k+1-m)/2 \le k(k+1)/2 .
\]
The middle expression on the right counts the first $m$ terms of
the arithmetic progression, even if some of its last terms would
be nonpositive. Discarding these only increases the available sum.

\begin{proposition}\label{prop:price}
For a label at height in group $j$, a lookup costs
$O(R_H^2\,2^j)$ elementary operations. Its guide can be built in
$O(R_H^4\,2^k)$ elementary operations in addition to the two
immediate child constructions.
\end{proposition}
\begin{proof}
The two calls in Lemma~\ref{lem:two} reach trivial solvers or
drop at least $k-j$ heights, entering strictly earlier groups.
The lookup recursion therefore has at most $2^{j+1}-1$ nontrivial
nodes each with $O(R_H^2)$ work, plus the constant leaves. In
construction the immediate children may still belong to group $j$.
Their lookups satisfy the just-proved bound. Thus~\eqref{eq:build}
costs at most a constant times
\[
 2^{k-j}R_H^2(R_H^2+R_H^2\,2^j)=O(R_H^4\,2^k).
\]
The two exponents add to $k$ even for guides very high in the tree.
\end{proof}

\head{Tracing the pending solver}
Return to the example in Table~\ref{tab:example}, on row $3$ with
$b=8$. Take $m=3$ and $u=1$, as in the batch algorithm. The last
group contains first letters $1,2$. Only $1$ occurs in the left word.
Here $H=4$ and $k=3$, so the root guide has stride two. Its four
terminals have width four.
\begin{itemize}
\item The rightmost active terminal under the left child is $[5,8]$.
Its witness at $5$ uses the very profile being queried. Equality
directs the walk right, leaving $[5,8]$ pending.
\item Now the left child is $[9,12]$. Its witness is at $9$ on the
last padded row $15$ with $b=16$. The reflected word is $(11,15,10,7)$
and the witness jumps are at $7,15$. Just after $N-9=7$ the query
profile jumps and the witness does not. The walk turns left.
\end{itemize}
The two solvers return $5$ and $9$, both with score $27$. The
pending site wins the tie. Subtracting $N+y=24$ gives three.

\section{Total work and the choice of strides}\label{sec:bill}
At a cut of length $D=R-P$, combining~\eqref{eq:labels} with
Proposition~\ref{prop:price} gives
\[
 O\!\left((D+1)R_H^6\,2^{u+k}\right)
\]
elementary operations, counting even the creation of temporary
structures during probes. There are $O((D+1)R_H^2 2^u)$ guide
roots and at most $O(2^k)$ nodes per guide. Each link to a previously
built solver or witness tree takes a constant number of words.
The work bound also covers the creation of all their substructures.

To answer a question, find its cut, build one continued right profile
and apply the already prepared solvers for at most $1+\floor{H/u}$
left groups. Take the maximum of the decoded answers. This is exact
by~\eqref{eq:split}, Lemma~\ref{lem:decode} and the solver construction.
Summing over the index tree bounds the elementary operations in
preprocessing and in a single question, respectively, by
\begin{equation}\label{eq:units}
 O\!\left(nR_H^7\,2^{u+k}\right),
 \qquad
 O\!\left(R_H^2(1+\floor{H/u})\,2^m\right).
\end{equation}
No term multiplies the two numbers of versions across a cut. Even
if all questions use the root, or all lie in a single small subtree,
only the second bound repeats for each question. There is no minimum
width, height, density or answer size required. In particular the
same histories handle the single-column and single-value cases.

\subsection{From elementary operations to word bounds}
We state here the dictionary costs proved in Section~\ref{sec:machine}.
With $w=2(K+2H+4)$, choose a digit width $e\ge1$, radix $B=2^e$
and depth $\delta=\ceil{w/e}$. An elementary operation costs
$O(\delta)$ transitions. All auxiliary space, including the
initialization of reserved cells, costs at most $O(B)$ words
and time per transition on construction. Setup must reserve space
also for the largest permitted single question. The second expression
in~\eqref{eq:units} fits the first for the parameters below. Each
later question pays just $O(\delta)$ time per elementary operation,
including rollback. For a cold batch, charge the full $O(B\delta)$
factor to every operation.

\begin{table}[ht]
\centering\small
\caption{Four static schedules. Construction costs
$O(nR_H^8\,2^E)$ time and words. The last column gives time
per independent query, up to constants. Write
$h=\floor{\sqrt H}$, $s=\floor{\sqrt{2H}}$ and
$K_z=\floor{H/z}+\floor{z/2}$.}\label{tab:schedules}
\begin{tabular}{@{}lcccll@{}}
\toprule
Setting & $m$ & $u$ & $e$ & $E$ & Query\\
\midrule
Batch  & $s+1$ & 1 & 1 & $s$ & $R_H^4\,2^s$\\
Middle & $h+1$ & 1 & 1 & $h+\ceil{h/2}$ & $R_H^4\,2^h$\\
Quick  & $L$ & 1 & 1 & $K_L$ & $R_H^5$\\
Wide   & $J$ & $\floor{k/2}+1$ & $\floor{H/(2J)}+1$ &
 $2K_J$ & $R_H^2(L+2)(J+2)^2$\\
\bottomrule
\end{tabular}
\end{table}

In all four rows of Table~\ref{tab:schedules}, $1\le m\le H+1$,
so $k\le H+1$ by considering $m=1$ and $m\ge2$ separately.
For the first row $H/(s+1)<(s+1)/2$, giving $k\le s+1$.
For the second $H/(h+1)<h+1$, giving $k\le h+\ceil{h/2}+1$.
For the last two, $k=K_m+1$. In the wide setting,
$u+e\le k+2$, $\delta=O(J+2)$ and $H/u\le 2J$.
Use $2^L\le2(H+1)$ and $2^J\le2(L+1)$. Substitution in
\eqref{eq:units} gives every row of the table, using
$\delta=O(R_H)$ for construction. In the batch setting the setup
and all $n$ questions together cost $O(nR_H^8\,2^s)$. Since
$H=\log_2 n+O(1)$, we have $s=\sqrt{2\log_2 n}+O(1)$,
giving Theorem~\ref{thm:batch}.

\head{Uniformity of the exponents}
All four exponents $E$ are $o(H)$ since $L,J$ tend to infinity
and are $o(H)$. For any fixed $d\ge1$, eventually
$d(E+8\log_2 R_H)\le H-1\le\log_2(n+1)$.
Enlarging a constant to cover the finite initial range proves that
the $d$th power of the construction cost is at most
$D_d(n+1)^{d+1}$. The $d$th power of the query cost is bounded by
$D_d(n+1)$, with a possibly larger $D_d$. There is no dependence
on $d$ in the programs. The formal proof uses integer inequalities
for these statements.

\subsection{Wide settings}\label{sec:wide}
We will also use a slower growing choice of $m$. Write $\sigma(H)$
for the number of applications of $\lid$ needed to reach a value
at most three, starting at $H$. This is unbounded and
$O(\log^* n)$. Indeed $\lid(x)<x$ for integers $x\ge4$ and,
for $x\ge256$, $\lid(\lid(x))\le\log_2 x$. For the latter use
$\lid(x)\le\log_2 x+2$ and
$\log_2(z+2)+2\le z$ for $z\ge8$.
Every fixed number of applications still gives an unbounded
function of the initial size. Use
\begin{equation}\label{eq:wide}
 \begin{aligned}
 m_{\rm reg}&=J,&
 m_*&=\min\{J,\max\{4,\floor{\lid(\sigma(H))/5}\}\},\\
 k&=K_m+1,& u&=\floor{k/2}+1,\qquad e=\floor{H/(2m)}+1 .
 \end{aligned}
\end{equation}
The last line applies for either choice of $m$. Both give $k=o(H)$,
$\delta=O(m+2)$ and $H/u\le 2m$. In the wide row of
Table~\ref{tab:schedules} we can take $m=m_*$ too, replacing
$J$ by $m$ in the last four columns. For this choice,
\begin{equation}\label{eq:star}
 (m+2)^5\,2^m = O(\sigma(H))=O(\log^* n).
\end{equation}
In fact put $z=\lid(\sigma(H))$. For $z\ge20$ use $m\le z/5$,
$(z/5+2)^5=O(2^{4z/5})$ and $2^z\le2(\sigma(H)+1)$.
Smaller $z$ give bounded $m$. The iteration in the program stops
after at most $H$ iterations. The total cost of the bit length
loops is $O(R_H)$, since above a fixed threshold each new length
is at most half the previous one.

\section{A faster static index}\label{sec:fast}
Use either wide setting from~\eqref{eq:wide}, and write $Z=2^u$. Then
$2^k\le Z^2$, $B\le Z$ and $1+\floor{H/u}=O(m+2)$.
A guide search makes up to $k=\Theta(H/m)$ turns before the two
recursive calls. Allowing a binary tree path at every turn
contributes another factor of order $H$ to the bound. We remove that factor
by tabulating two operations. The first locates a terminal from
the row. The second compares a witness to a piece of a right
profile. All needed pieces come from a small catalog.

\subsection{Enumerating groups and guides}
At each cut, make a list for each history by following the insertion
path in each new version, also listing a path in the empty version.
Every outer node occurs on the list, possibly many times. Indeed
an untouched node was already present and all empty nodes of equal
height coincide. There are at most $(D+1)(H+1)$ entries per list.

At an outer node of height $d$, write
$\lambda=2^{\max(d-u,0)}$. There are $2^d/\lambda\le Z$ paths to
consider, named by their offsets $0,\lambda,\dots,2^d-\lambda$.
For each one compute the group's envelope and the outer node
reached, including the final leaf in the band exactly when
$\lambda=1$. One can descend first and add siblings on the way
back. This uses at most $u$ splices and costs $O((u+1)R_H)$.
Store the results under the outer handle, widths and offset.
A query rounds its relative offset down to a multiple of $\lambda$,
looks up the group, subtracts the rounded offset and continues at
the returned node. It takes $O(m+2)$ operations to retrieve the
whole sequence on either side.

For clarity we give the list bounds used to justify construction,
including sorting and auxiliary integer sizes. Put
\[
 \begin{aligned}
 C&=(D+1)(H+1)Z, & A&=C(u+1)R_H,\\
 V&=(D+1)\big(2R_H(H+1)+2(H+1)+1\big),&
 U&=C+2(A+V).
 \end{aligned}
\]
On either side the number of groups is at most $C$, the number
of additional positive labels is at most $A$ and the history
contributes at most $V$ by the insertion count in
Lemma~\ref{lem:history}. Here the two terms $R_H(H+1)$ in $V$
allow for the gather and rebuilding the path, and the other terms
cover the leaf update and empty structures. In particular
$U\le 13(D+1)R_H^3Z$.

Build the ordinary solvers from the left groups, with sharing as
in Section~\ref{sec:construct}. To access \emph{every} nontrivial
guide during further preprocessing, start with the list of left
roots. At each positive height sort by location and then
lexicographically by the jump string. Discard duplicates, save
the resulting list and pass down both children of each
positive-mass entry. Zero subtrees stop here. Each level has input
size at most $U$, even including duplicates and zero entries, as
the preceding level expands at most $A+V$ distinct positive
labels. The keys in this traversal are the same absolute labels
as in solver construction. Each nontrivial solver reachable from
a group, even by following several guide terminals, has its own
entry.

\subsection{Finding a rightmost active terminal}
Fix any subtree $T$ within a single guide. Its activity intervals
still refer to the contest of the guide root. For a row cell
$[a,c)\subseteq[0,N)$, simulate the descent to the rightmost
active terminal, testing the right child's activity at $a$.
If either endpoint of any right-child interval tested lies
strictly between $a$ and $c$, return a request to refine the cell.
Otherwise store the terminal reached. In the latter case the same
sequence of decisions holds throughout the cell. Whenever $T$ is
active at the query row, the stored terminal is therefore correct,
even if $T$ was inactive at $a$.

Store this result on $[0,N)$. For every activity endpoint $p<N$
in $T$ and every binary height $d=0,\dots,H$, take the aligned
cell of width $2^d$ containing $p$. Prepare results for \emph{all}
its subcells of width $2^{\max(d-u,0)}$. Any request to refine
has such an endpoint in the interior, so the next lookup for the
query row is covered. There is no refinement at width one.
A search takes $O(m+2)$ elementary operations.

Each $T$ has $O(2^k)$ endpoints. There are $O(2^k)$ choices of
$T$ per guide. Even preparing the cells with repetitions, each
by an independent $O(k+1)$ simulation, costs
$O(R_H^2 2^{2k}Z)=O(R_H^2 Z^5)$ operations per guide. This
also pays for walking the trees and concatenating endpoint and
witness lists. We collect at most
\begin{equation}\label{eq:stamps}
 W=HU\,2^k\le 13(D+1)R_H^4Z^3
\end{equation}
witness profiles from all the guide terminals at this cut. We
stop collecting at a terminal and process any solver linked
there through its own list entry. With the sorting cost justified
below, all work through this step is bounded by
\[
 O\!\left(UR_H^4 2^k+HU(R_H^2+R_H^2 Z^5)\right)
     =O\!\left((D+1)R_H^7 Z^6\right).
\]

\subsection{Ranking intervals in the right catalog}\label{sec:ranks}
The initial list consists of the continued witness profiles in
\eqref{eq:stamps}, the right group envelopes and the all-one jump
string. From now on only strings of jumps matter. Within each
height we can forget absolute locations.

\begin{lemma}\label{lem:books}
One can preprocess the catalog in $O((D+1)R_H^9Z^6)$ elementary
operations to compare two initial strings lexicographically
on any common interval of coordinates in $O(m+2)$ operations.
\end{lemma}
\begin{proof}
\emph{Expansion.}
At a layer of height $d$, divide a string of length $2^d$ into at
most $Z$ children of length $\lambda=2^{\max(d-u,0)}$. If $\lambda>1$,
sort the input list by the whole string and coalesce equal strings
before passing the children to the next layer. Prepare the operation
of retrieving each child by the parent handle, widths and offset,
paying $O(u+1)$ per child. Equal parents have identical ordered
children. Thus a child of any input string can be retrieved by one
dictionary lookup and belongs to the next list.

At any height, except for zero and one strings, the number of
distinct handles needed is at most
\[
 S=W\big(H+R_H(H+1)\big)+U.
\]
Indeed right groups and history labels together use at most $U$.
An ordinary gather for one witness creates at most $R_H(H+1)$
labels and the continuation creates at most $H$ new mixed nodes
along one path. All other descendants are already accounted for.
The initial size and all subsequent list sizes before coalescing
are bounded by
\[
 M=W+U+1+(S+2)Z \le 68(D+1)R_H^6 Z^4.
\]
Expanding without coalescing would lose this bound.

\emph{Ranks.}
At each layer use the list \emph{before} coalescing. For each
ordered pair of child boundaries in nondecreasing order, rank the
strings on the interval between them, ties receiving the same
integer. This includes the whole string and empty intervals. There
are at most $(Z+1)^2$ pairs. To compare strings for a sort, zero
their jumps beyond the upper endpoint, then compare the suffix
starting just beyond the lower endpoint as in Lemma~\ref{lem:aim}.
Zeroing replaces whole subtrees along one boundary path. Thus
the cost per comparison, including any new nodes, is $O(R_H)$.

Use mergesort, dropping duplicate keys during a merge. Split lists
by alternating elements. From a sorted list of representatives
build a search tree with a rank at each leaf in order, starting
at zero. Split into two contiguous halves by advancing two cursors
at rates one and two. Use the first key of the right half as pivot,
turning left for a strictly smaller key. Searching with \emph{each
original entry} assigns it the right rank, since a representative
with its key must exist. Store all these searches in the dictionary.
A later rank lookup pays only for supplying the same interval,
context and handle. Handles of contexts and of the next layer are
passed directly, without traversing the lists.

Here are explicit size checks so that ranks do not require an
unbounded integer primitive. Since $N\ge2$, adding two quantities
bounded by $N^p,N^q$ gives at most $N^{1+\max(p,q)}$.
Use $H+1\le N$, $D\le N$, $u,k\le H+1$ and $Z,2^k\le N^2$.
In the expressions above we can take the following exponents.
\[
\begin{array}{c|rrrrrrrr}
 &C&A&V&U&W&H+R_H(H+1)&S&M\\ \hline
 p&5&9&9&12&15&4&20&24
\end{array}
\]
Thus $32$ base-$N$ digits suffice, including an increment after
the last rank. Increasing or comparing these digit lists takes
constant work. The list operations do not need a single-word
length counter. Each sort and search tree has depth at most $32H$,
by halving with rounding up. At each depth, merging or splitting
uses linear total work apart from key comparisons. For a list of
length $z$, a sort, construction of the search tree and searches
for all original entries cost $O((z+1)R_H^2)$ in total. This
justifies the earlier cost for sorting absolute labels as well.
The rank work over all layers is $O(R_H^3 M Z^2)$, covering also
whole-string sorting, expansion and storage. Substituting the
bound on $M$ proves the construction estimate.

\emph{Comparison.}
An empty interval gives equality. A whole string or any interval
at the last layer takes one rank comparison. Otherwise find the
first and last children intersecting the interval. When they
coincide, recurse only once. When they differ, compare in order
the part in the first child, the whole intervening children by
one rank comparison, and the part in the last child. Return at
the first inequality. This is lexicographic comparison by
concatenation. Every nontrivial recursive call below the root
contains an original endpoint. Full children stop immediately,
so each layer has only constantly many calls. The number of
layers is at most $1+\floor{H/u}$.
\end{proof}

\subsection{Splicing a query from ranked strings}
Retrieve the right groups for floor $y$. Assemble them from the
deepest group upward, in order of increasing first letters. Keep
the ordinary tree of the growing envelope. Also represent the
\emph{continued} profile by a stack of suffix replacements, with
the all-one string at the bottom. For the first group replace the
suffix after $y$ by that group's jumps. This gives the continuation
because the envelope is zero through $y$.

Suppose the ordinary envelope $f$ so far is extended by a higher
group $g$. Splice the ordinary trees to get $z=\max(f,g)$. Find the
largest $i\le N$ through which $f$ and $z$ agree, using the first
unequal jump of their trees or taking $i=N$ if there is none.
This takes $O(R_H)$ by handle equality and one descent.
Push the instruction to replace all jumps strictly after $i$ by
those of $g$. To verify it, if $i<N$ then
\[
 g(i)\le f(i),\qquad g(i+1)> f(i+1).
\]
The jumps are zero or one, so $g(i)=f(i)$. By
Lemma~\ref{lem:splice} the new envelope uses $g$ from $i+1$ onward,
and even the first changed jump is exactly the jump of $g$.
Also $i\ge y$. Consequently the prefix of ones is preserved and
the stack represents the required continuation. A later replacement
can partly or entirely supersede an earlier one.

After the last splice also form the usual continued tree for use
in numerical score comparisons. Building both representations takes
$O(R_H(m+2))$ elementary operations. For a direction test compare
the witness string to the stack on the requested suffix. Split the
comparison at the newest replacement, recursively comparing the
earlier part against the older stack and then comparing the later
part against the replacing string. Clip both parts to the requested
interval, omitting empty parts. At most one call continues to an
older stack per level. Each direct comparison is covered by
Lemma~\ref{lem:books}, since it uses a witness against a right
group or the all-one string. Thus the cost per turn, including
finding the terminal, is $O((m+2)^2)$.

\begin{proposition}\label{prop:swift}
With the parameters~\eqref{eq:wide}, the accelerated index takes
$O(nR_H^{11}\,2^{7u})$ construction time and words. The
query time is $O(R_H(m+2)^4\,2^m)$, in particular
$O(HLJ^4)$ for $m_{\rm reg}$ and
$O(H\log^* n)$ for $m_*$.
\end{proposition}
\begin{proof}
The search makes exactly the decisions proved correct in
Lemma~\ref{lem:two}. Each guide visit now costs
$O(R_H(m+2)^2)$ excluding recursive calls, including the numerical
comparison. There are $O(2^m)$ visits per left group and $O(m+2)$
groups. Finding the cut, obtaining the histories, forming the
right profile and decoding all answers fit in
$O(R_H(m+2)^3\,2^m)$ elementary operations per query.
Multiply by the dictionary depth $O(m+2)$ and use
$2^J\le2(L+1)$ or~\eqref{eq:star}. Construction at one cut
costs $O((D+1)R_H^9 Z^6)$ elementary operations from the two
catalogs and guide construction. Sum over the index tree and
charge $O(R_H Z)$ for dictionary operations and reservation,
including the space for one question. This gives
$O(nR_H^{11} Z^7)$ time and words.
Since $u=o(H)$ the setup factor is subpolynomial.
The query factor beyond $R_H$ is $(H+2)^{o(1)}$.
\end{proof}

\section{Searching many boundaries at once}\label{sec:blocks}
A remaining factor of order $H$ comes from binary decisions in
each guide. To remove it we arrange that several levels of the
search reduce to \emph{one} monotone threshold problem. The
right input to this problem must already be in a catalog. A
new stack of replacements at query time would not suffice.
We first explain how to dispense with this stack.

We use $m=m_{\rm reg}$ or $m=m_*$ as in~\eqref{eq:wide}, or
$m=\min\{J,b_0\}$ with a fixed power of two $b_0\ge4$.
Keep $k,u,e,Z$ as before. Put
\begin{equation}\label{eq:window}
 \beta=\max\{4,m\},\quad
 \Delta=1+\floor{H/\beta^2},\quad
 \mu=1+\floor{H/\beta},\quad
 \rho=1+\floor{32H/\mu},\quad A_0=2^\Delta .
\end{equation}
We will search up to $\Delta$ levels in one step. The two rank
parameters $\mu,\rho$ are used in Section~\ref{sec:moments}.
In particular $\Delta\le\mu\le k$ and $\rho\le32\beta+1$.

\subsection{Replacing a band by a genuine profile}
For the right groups of Section~\ref{sec:fast} we have retained
the jump trees, without the original row or band endpoints.
A positive group can be used directly, by recovering a compatible
row and a floor from the tree.

\begin{lemma}\label{lem:restore}
Let $F=F_{V_x,p,q}$ have positive mass. Let $y'$ be one less
than the first positive jump position, and $r'$ the first row
with $S_{V_{r'}}(y',N)\ge F(N)$. Then
\[
 p\le y'<N,\qquad r'\le x,\qquad S_{V_{r'}}(y',v)=F(v)
 \quad(0\le v\le N).
\]
\end{lemma}
\begin{proof}
Take the suffix starting at the earliest occurrence $z$ in
the band. It is some $V_j$ with $j\le x$. In this suffix a
chain beginning above $q$ can be lengthened by prepending $z$.
So $F=S_{V_j}(p,\cdot)$. There is no letter of this suffix in
$(p,y']$, since even one would give a positive score there.
We can raise the floor to $y'$. Thus $r'\le j$. With fixed
floor these scores are nondecreasing in the row at every cap.
At $N$ the scores for $j$ and $r'$ agree. Their difference is
nonnegative and nondecreasing above the floor by
Lemma~\ref{lem:valley}, so they agree everywhere.
\end{proof}

For each right group perform both searches by bisection, using
the right history. This costs $O(R_H^3)$ per group, including
forming the continued profile $g_{r',y'}$. Retain the recovery
by tree handle. If the same tree represents several bands,
Lemma~\ref{lem:restore} applies to each one.

A query tries every pair of left and right groups, at most
$O((m+2)^2)$ pairs. In~\eqref{eq:split} each of the two scores is
the maximum over its groups, so this exchange of maxima is exact.
For a left group $f$ always consider $f(b)$. If the right group
has zero mass, or $N-y'\le a_0$, this suffices. Otherwise call
the solver against $(r',y')$ and apply Lemma~\ref{lem:decode}
with cap $N-y'\le b$. This accounts for splits up to the
recovered cap, including the right-only choice. Beyond it
the ordinary right score is zero, so the remaining splits are
covered by $f(b)$.

\subsection{One row shared by all comparisons}
For the rest of the search, let $(x,y)$ denote the \emph{recovered}
pair. Fix a positive label of height $d>0$ on the left.
From here on we number a site $t$ by its \emph{offset} $t-1$.
Thus a contest on $I=[p,p+2^d)$ uses~\eqref{eq:contest} at
sites $i+1$ for $i\in I$. Write $w(x,y)$ for the winning offset.
In particular the right contribution at $i$ is $g_{x,y}(N-1-i)$.
The ordinary solver is already built, so preprocessing may use its
probes.

If the stride at this height is $h_0$, put
$d_0=\max\{d-h_0,0\}$. Subdivide $I$ into \emph{atoms} of length
$2^{d_0}$, even in zero subtrees. Compute each atom's activity
interval $[e',f')$ by Proposition~\ref{prop:active} and list the
row $f'-1$ for it, using zero for a negative result. The entries
from empty intervals are harmless. For row $x$ choose the least
listed $X\ge x$. Such an entry exists. In fact the atom containing
$w=w(x,y)$ has an interval containing $x$, so its last row is
at least $X$. Consequently
\begin{equation}\label{eq:twin}
 \text{some winner on row $X$ belongs to the same atom as $w$.}
\end{equation}
This is all the search needs. Other atoms can have different
activity on the two rows.

We can find $X$ in $O(m+2)$ elementary operations. For every
listed position and every height, consider its aligned cell.
For each subcell $[l,r)$ obtained by going down $u$ levels or to
unit width, store the least listed entry at least $l$, allowing
an absent marker. Use the same rule on the whole row range.
If the stored number is at least $x$, it is the answer for $x$
in that cell. Otherwise the cell contains a listed position
and we may descend. An eligible answer exists and descent
cannot continue at unit width. Even scanning the entire list
to compute each stored result costs only $O(R_H Z\,2^{2k})$
per label.

At every listed $X$, for every boundary $t$ of atoms, including
the two ends of $I$, let
\[
 Y_t=\min\bigl(\{y:w(X,y)<t\}\cup\{N\}\bigr),\qquad
 L_t=w(X,Y_t),\qquad R_t=w(X,Y'_t),
\]
where $Y'_t=\max(0,Y_t-1)$ if $L_t<t$, and $Y'_t=Y_t$
otherwise. Store $L_t,R_t$ and the tree $g_t=g_{X,Y_t}$.
If there is any winner below $t$, $L_t$ is the greatest such
winner. If there is one at least $t$, $R_t$ is the least such
winner. Both assertions follow from monotonicity in the column.
In particular, by~\eqref{eq:twin}, for aligned atom boundaries
$a\le t$,
\begin{align}
 a\le w<t &\ \Longrightarrow\ a\le L_t<t
   \text{ and }L_t\text{ is in or after the atom of }w,\label{eq:lt}\\
 w\ge t &\ \Longrightarrow\ R_t\ge t
   \text{ and }R_t\text{ is in or before the atom of }w.\label{eq:rt}
\end{align}

\subsection{The threshold and two exact tests}
Suppose $[a,c)\subseteq I$ is a current aligned interval, called
a window. For a boundary $a\le t\le c$, put $g=g_{x,y}$ and define
$D_t(v)=g_t(v)-g(v)$. Use the predicate
\begin{equation}\label{eq:drop}
 \mathcal D(t):\quad
 \exists v\in[N-t,N-a]\quad D_t(v)<D_t(N-t).
\end{equation}
By the valley property, this is equivalent to the jumps of $g_t$
being lexicographically smaller than those of $g$ on
$(N-t,N-a]$. Equivalently, some jump of $g$ there is absent
from $g_t$. Indeed any decrease is preceded by no strict increase.
The predicate is false at $a$ and monotone in $t$. The comparison
interval grows, the column $Y_t$ is nonincreasing, and the jumps
of $g_t$ can only be lost, by Corollary~\ref{cor:padded} for a
fixed row.

\begin{lemma}\label{lem:trim}
With the rows and columns above,
\[
\begin{aligned}
 \neg\mathcal D(t),\qquad w\ge a,\quad L_t<t
 &\quad\Longrightarrow\quad w\ge L_t,\\
 \mathcal D(t),\qquad R_t\ge t
 &\quad\Longrightarrow\quad w\le R_t .
\end{aligned}
\]
\end{lemma}
\begin{proof}
When the predicate fails, $D_t$ is nondecreasing on $[N-t,N-a]$.
If $a\le w<L_t<t$, the smaller offset $w$ gained at least as
much as $L_t$ on going to the stored profile. It could not have
lost strictly, contrary to $L_t$ winning there.

When the predicate holds it still holds with the column $Y'_t$
in place of $Y_t$, since $Y'_t\le Y_t$. The difference with that
replacement is nonincreasing on $[0,N-t]$ by the valley property
and a strict decrease after $N-t$. If $w>R_t\ge t$, the larger
offset $w$ gained at least as much as $R_t$ on going to this
profile. But it started strictly ahead of $R_t$ and the latter
wins there. This is impossible.
\end{proof}

Keep a window $[a,c)$ of width $2^h$ and a pending offset $p'$ in
$I$. The invariant says that $w$ is in the window, or $w<a$
and $p'$ is in its atom. Start with $I$ and its first offset.
If $h=d_0$, return $p'$ and $a$ as representatives of the two
possible atoms. Otherwise let $v=\max(d_0,h-\Delta)$ and divide
the window into $2^{h-v}$ children of width $2^v$. Find the last
child whose left endpoint fails~\eqref{eq:drop}. Denote that
child by $[l,r)$. If $r<c$, then $\mathcal D(r)$ holds.

We have exact directions from Lemma~\ref{lem:aim} at $L_l,L_r$
using the corresponding stored columns. A left direction at
$L_t$ certifies $w\le L_t$, a right direction $w\ge L_t$.
The following rules use at most two of these comparisons.
A return of two offsets means that one is in the winning atom.

\begin{enumerate}
\item If $L_l\in[a,l)$, on a left direction return $p',L_l$.
On a right direction replace $p'$ by $L_l$. Otherwise leave
$p'$ unchanged. We may now take $l$ for the new lower endpoint.

Indeed if $a\le w<l$, then $L_l\in[a,l)$ by~\eqref{eq:lt}.
Lemma~\ref{lem:trim} gives $w\ge L_l$, so the two are in the
same atom. A left direction here excludes $w\ge l$.
A right direction excludes $w<a$ and permits the replacement.
\item If $r<c$ and $L_r\notin[l,r)$, return $p',R_r$.
If $r<c$ and $L_r\in[l,r)$, on a right direction return
$L_r,R_r$. In the other cases continue in $[l,r)$ with the
current $p'$.

For $w\ge r$,~\eqref{eq:rt} and Lemma~\ref{lem:trim} put
$R_r$ in its atom. For $l\le w<r$,~\eqref{eq:lt} gives
$L_r\in[l,r)$, and $w\ge L_r$ would put $L_r$ in its atom.
A right direction at such an $L_r$ also excludes $w<l$.
A left direction makes it safe to continue by excluding $w\ge r$.
\end{enumerate}
These arguments prove the invariant and the validity of all
early returns. Since each window step removes $\Delta$ levels
or reaches an atom, there are at most $\ceil{k/\Delta}=O(m+2)$
steps. For this estimate use $\beta=O(m)$ and
$H/(m\Delta)\le\beta^2/m$. Recurse on the two returned atoms,
and choose the better of the two sites as before, with the same
tie rule. A zero subtree simply uses its first offset. This is
another implementation of a solver, with the same bound $O(2^m)$
on visits, once we have a fast threshold search.

\head{Example}
Use the contest of Table~\ref{tab:example} on row $2$ with $b=8$
and four atoms of width four. Their last active rows for the
first three atoms are $15,3,15$. The fourth is never active.
Thus the stored row is $X=3$, on which the winner at $b=8$ is
in the correct atom. With $\Delta=1$ the first
window tests the middle boundary $t=8$. The largest cap with
winning site at most eight on row $3$ is eight. Both right
profiles jump at $1,\ldots,8$ and $10$, so the predicate is
false. We get $[l,r)=[8,16)$. The exact direction at $L_8=4$
keeps offset four pending.

In this second window the middle boundary is $t=12$. The stored
cap here is $16$ and the only stored jump is at seven. The query
has an extra jump at five in the comparison range $(4,8]$, so
the predicate is true. We get $[l,r)=[8,12)$. The exact direction
at $L_{12}=8$ is left, since the query jumps at eight. At the
atom the returned representatives are four and eight, for sites
five and nine. This agrees with the earlier walk.

\section{Two moments for simultaneous comparisons}\label{sec:moments}
Each threshold search has two inputs. One depends on the guide,
its stored row and the window. The other depends on the actual
right input and the window. We can afford to store the two
sets separately. How can we avoid tabulating their Cartesian
product?

\subsection{Lists of comparison keys}
For a window $[a,c)$ and child width $2^v$, use positions
$i=0,\ldots,A_0-1$. Position $i$ tests
\[
 t_i=a+2^v\min\{i,(c-a)/2^v-1\}.
\]
Thus short windows repeat the last left endpoint. A \emph{panel}
is an object with one comparison key at each position.
Use the primary key $(N-c,c-a,2^v)$ at every position, so panels
for different locations or scales are ordered consistently.
For equal primary keys compare the jump strings on
$(N-t_i,N-a]$ lexicographically, then break ties by a side bit.
A guide panel takes its jumps from $g_{t_i}$ with bit one.
A query panel takes its jumps from $g$ with bit zero.
For a matching pair the guide key is smaller exactly when
$\mathcal D(t_i)$ holds. The threshold is the largest $i$ for
which the guide key is larger. It always exists and repeated
positions map back to the correct child.

The panel names use trees for the whole aligned window and
indices for the comparison intervals. The interval lengths and
offsets are fixed by the primary key and $i$. A comparison need
only traverse the list to the $i$th entry, then compare suffixes
of two aligned trees. This takes $O(A_0+R_H)$ elementary
operations. We will charge it only in construction.

\begin{lemma}\label{lem:turn}
For two query panels, the strict order of their keys as $i$
increases can change at most once, ignoring ties. This also holds
if at each position the keys are replaced by any nondecreasing
function of the key at that position.
\end{lemma}
\begin{proof}
Only equal primary keys need attention. The two continued profiles
are from the same right history. Order them by row.
Their difference in one orientation is a valley. On the growing
suffixes of the aligned window a strict lexicographic inequality
in this orientation says there is a decrease of the difference.
It persists on every larger suffix. This proves the first assertion.
We can also include all-zero and all-one jump strings since their
comparisons with any jump string have a fixed weak order.
A strict inequality after a nondecreasing map requires the original
strict inequality in that direction, proving the second assertion.
\end{proof}

\subsection{A partial rank and a short identifier}
Start with one joint list of the panels at a cut. A state of
the search is a nonempty sublist with at most $2^h$ entries,
initially with $h=32H$. We justify this bound below.
At each position sort this list by the key there, retaining
multiplicities. Form a balanced search tree down to $\mu$
levels, stopping also at singletons. At a split use two
contiguous halves differing in size by at most one, pivoting
on the first entry of the right half.

For a search key define a \emph{partial rank}. A leaf returns
zero. With $j>0$ levels left, a key strictly below the pivot takes
its left rank, equality returns $2^j-1$, and a strictly greater key
takes $2^j$ plus its right rank. These numbers are nondecreasing
in the key and lie between $0$ and $2^{j+1}-2$, by induction.
At the root they are less than $M_0'=2^{\mu+1}$.
Two unequal keys with equal partial ranks must follow the
same path to a leaf, since the three rank ranges are disjoint.
If both are present, this leaf contains both objects and has
size at most $2^{\max(h-\mu,0)}$. A singleton never causes
such a collision.

\begin{lemma}\label{lem:moment}
For query panels in a state, the vector of partial ranks
$(z_0,\ldots,z_{A_0-1})$ is identified by the pair
\[
 \left(\sum_i z_i,\quad \sum_i (2i+1)z_i\right).
\]
Consequently there are at most $(A_0^2 M_0'+1)^2$ different
query rank vectors.
\end{lemma}
\begin{proof}
Suppose the pairs agree for two vectors and subtract
coordinatewise. By Lemma~\ref{lem:turn} we may orient the
difference $d_i$ and choose $p$ so that $d_i\ge0$ for $i<p$
and $d_i\le0$ thereafter. Subtract $2p$ times the first equality
from the second to get
\[
 \sum_i(2i+1-2p)d_i=0.
\]
All terms are nonpositive and every nonzero difference would
give a negative term. Thus the vectors are equal. Both sums are
nonnegative and bounded by $A_0^2 M_0'$.
\end{proof}

For example, the arbitrary rank vectors $(1,0,1)$ and $(0,2,0)$
would give the same two sums. Their order changes twice, which
is why they cannot occur together on the query side. No
restriction is needed on the relative orders of guide panels.

\subsection{A prepared bisection}
In a state, ordinary bisection for the last false test maintains
a closed index range $[l,r]$ starting with $[0,A_0-1]$.
At $i=\ceil{(l+r)/2}$ a strictly smaller guide rank sends
the search to $[l,i-1]$, a strictly greater one to $[i,r]$.
On a collision return the unresolved index $i$. With no
collision this yields the answer in at most $\Delta$ decisions.
Represent the ranks for such a bisection by a complete binary
tree of depth $\Delta$, labelled at each internal node by the
rank at its midpoint. A comparison of two such trees descends
their corresponding children and returns either the final
interval or an unresolved index.

Prepare this computation as follows.
\begin{enumerate}
\item Store the partial rank and reached leaf list for every
object at every position, using an empty list for pivot equality.
Also prepare each object's labelled bisection tree. The program
allows every initial pair of bounds and pays for all $A_0^2$ pairs.
It uses only $[0,A_0-1]$ for the full bisection.
\item Sort the query panels by the pair of sums and discard
duplicates. Compare each object against each retained query
representative by the bisection above, storing the result by
the pair of labelled trees and the initial bounds. By
Lemma~\ref{lem:moment}, any other query with the same sums
supplies the exact same labelled tree. Interning makes these
lookups exact. This step need never enumerate all rank vectors
over the alphabet $[0,M_0')$.
\item At every position recursively prepare each leaf list with
at least two members, replacing $h$ by $\max(h-\mu,0)$.
\end{enumerate}

To look up an answer, use the two tree handles in the current
state. If the result is a collision at $i$, the distinct side
bits ensure that the actual keys are unequal. Use the stored
leaf list at $i$ to go to its prepared state and restart the
full bisection. The same threshold is sought in every state and
the invariant that both panels belong to the list is preserved.
Each collision reduces $h$ by $\mu$ or reaches zero. Thus at
most $\rho+2=O(m+2)$ constant-cost lookups, up to a constant
factor, suffice. The computations preparing the lookups are
described by their call keys in Section~\ref{sec:machine}.

\begin{lemma}\label{lem:prep}
For a joint list of size $q\le 2^{32H}$ all states together
cost $O(1+q R_H^3 Z^{16} 2^{(\Delta+1)\rho})$ elementary
operations to prepare.
\end{lemma}
\begin{proof}
Here $A_0\le Z^2$ and $M_0'\le2Z^2$. In one state of size $z$,
sorting by all $A_0$ keys and halving costs
$O(z A_0 R_H(A_0+R_H))$, including the cost of comparisons.
An individual partial rank can be found in $O(R_H^2 Z^2)$
operations including finding the tree on a list and making at
most $\mu$ comparisons. Allow $O(R_H^2 Z^4)$ operations per
labelled tree, even recomputing its partial ranks. This covers
the sums as well. Sorting by the sums costs $O(z R_H)$.
Each object pays for at most $A_0^2$ trees and at most
$(A_0^2 M_0'+1)^2=O(Z^{12})$ comparisons of pairs of trees,
including rebuilding both trees each time. Bisection itself takes
$O(\Delta+1)$ steps. Thus $O(z R_H^3 Z^{16})$ suffices, including
the traversal of all leaf lists.

At one position the leaf lists partition the entries, even if
some keys would have stopped at pivots. Thus the sum of child
sizes is at most $A_0z$. Count all repetitions. There are at
most $\rho$ descents from the initial state, so the total
size is at most
$q\sum_{j=0}^{\rho}A_0^j\le q(A_0+1)^\rho\le q2^{(\Delta+1)\rho}$.
The empty initial list takes constant work.
\end{proof}

\subsection{Building the actual lists}
We give details of enumeration and storage. At a cut of length
$D$, use the left and right groups and the list of left guide
roots of Section~\ref{sec:fast}. Use the same $U$, which satisfies
$U=O((D+1)R_H^3 Z)$ and $U\le N^{12}$. The following upper
bounds on list sizes will be useful.
\[
\begin{aligned}
 G_0 &= HU\,2^k(2^k+1),\\
 S_0 &= (G_0+U+1+U) +
 \big((G_0+U)(H+R_H(H+1))+2U+2\big)Z,\\
 Q_0 &= 3G_0+S_0(H+1)^2 .
\end{aligned}
\]

\head{Guide panels}
At most $HU$ positive nonsingletons require a row list.
There are at most $2^k$ atoms per label, hence at most $2^k$
listed rows, counting repetitions. On each listed row store
one sample at each of the at most $2^k+1$ atom boundaries.
Generate every possible nonterminal window of the search on
that row by visiting the binary tree down to the atoms.
It has fewer internal nodes than atoms. Both sample count
and guide panel count are bounded by
$G_0=O((D+1)R_H^4 Z^5)$. Computing the panels from the samples
prepares their retrieval by row, position and width.

The cost per ordinary probe is $O(R_H^2 2^k)$, by
Proposition~\ref{prop:price} and the history bound. Computing
all activity intervals for the atoms takes at most
$O(R_H^4\,2^{2k})$ operations per label. Each boundary sample
takes $O(R_H^3 2^k)$ by column bisection. Even allowing one such
sample cost per position of a panel and a factor $O(R_H)$ for
the tree traversals gives $O(R_H^4 Z^8)$ per label, since
$A_0\,2^{3k}\le Z^8$. This also covers row selection tables.
The total per cut through this stage including the ordinary
solvers, the sorting of labels and all right group recoveries
is $O((D+1)R_H^8 Z^9)$.

\head{Catalog and access}
For the exact comparisons in the two trimming steps, run
Lemma~\ref{lem:books} on the stored sample profiles and
the continued profiles from right group recovery, with a
constant string included. For numerical reads and restrictions
also keep a catalog of the left group trees and the recovered
right trees. In the two procedures the size of every layer list,
even before coalescing, is bounded by $S_0$. Indeed we have
at most $G_0+U$ continued profiles, each adding at most
$H+R_H(H+1)$ mixed nodes to the history and group labels.
The extra $2U$ covers the initial labels of both sides, and
expansion after coalescing costs at most $Z$ per distinct
parent including constant strings. For the numerical catalog
expand one binary level at a time.

For every distinct tree handle in the numerical catalog, prepare
the following calls down to each depth of at most $u$ further
binary levels. For each position at that depth, store the subtree
handle and the mass strictly to its left in this tree. This takes
$O(R_H^2 Z)$ work per handle by independent descents.
A prefix read or retrieval of an arbitrary aligned subtree now
takes $O(m+2)$ operations by grouping levels. In score comparisons
we use the original left group tree, so we can read an unnormalized
score at any offset. To recurse on an atom, round its representative
down to the aligned boundary, retrieve the left subtree there
from the original group tree and use its absolute label with
the same cut context.

\head{Query panels}
A query needs the recovered right tree only on the reflected
window for a threshold test. Enumerate the mixed absolute labels
of the continued right inputs, where mixed means the mass is
strictly between zero and the width. For each binary height,
sort by absolute position and jump string, coalesce equal keys
and send the two children of each remaining mixed label down
one level. Neither constant kind has a mixed descendant.
The preceding count of mixed nodes was by absolute label, so
$S_0$ bounds each level here too. For every mixed label include
a query panel for each possible power of two child width. For
the two constant kinds include two query panels per guide panel
at its location and scale. Thus $Q_0$ bounds the joint list size.
The numerical catalog also prepares the untagged panel
computations for all these widths. A query can consequently
obtain its panel by a restriction and a prepared call, adding
the three primary fields. Absolute positions in the comparison
keys are essential in applying Lemma~\ref{lem:turn}.

The two further sizes are
$S_0=O((D+1)R_H^6 Z^6)$ and $Q_0=O((D+1)R_H^8 Z^6)$.
Using the same exponent rules as in Section~\ref{sec:ranks}
gives $G_0\le N^{18}$, $S_0\le N^{29}$ and $Q_0\le N^{32}$.
For example $H+R_H(H+1)\le N^4$, and before multiplication
by $Z$ the parenthesis in $S_0$ is at most $N^{26}$.
All list operations therefore use at most $32H$ levels of
halving. The two sums in Lemma~\ref{lem:moment} fit ordinary
source numbers since $2\Delta+\mu+1\le3H/8+4$ gives
$A_0^2 M_0'\le16N$.

Sorting the extra lists, building access tables, making the
query panels and ranking all intervals for exact comparisons
cost $O(S_0 R_H^3 Z^2+G_0 R_H^2 Z^2)$ by the layer bounds above.
The final simultaneous search preparation of Lemma~\ref{lem:prep}
dominates. All operations at the cut together cost
\begin{equation}\label{eq:cut-final}
 O\!\left((D+1) R_H^{11} Z^{22}\, 2^{(\Delta+1)\rho}\right).
\end{equation}

\subsection{Finishing the fast lookup}
The walk to a cut also needs to be fast. Use the smallest aligned
index interval containing $(l_0,r]$, and use its usual clamped
cut. At width one this is the left point, and at greater width
the query straddles the midpoint. Compute the height as follows.
Precompute the minimum containing height for every $(0,i+1]$
and for every $(\max(0,i-1),i+1]$, $0\le i<N$. Use bisection
on height and prepare the powers by doubling, for $O(N R_H)$
operations in all. First use the length $r-l_0$ to get the
smallest power of two at least this length, say $w_0$.
The aligned block of that width starting at
$w_0\floor{l_0/w_0}$ works if its upper end $b'$ is at least $r$.
Otherwise $l_0<b'<r$, and we take the containing height for
$(b'-1,b'+1]$. Indeed any containing block for the original
query contains those two positions. Conversely, their smallest
common block contains both neighboring blocks of width $w_0$,
which cover the query. These table lookups, including retrieving
a power, take a constant number of elementary operations.
In a padded part we still need only histories at the prepared,
clamped endpoints.

\begin{proposition}\label{prop:two}
With~\eqref{eq:wide} and~\eqref{eq:window}, also allowing
the fixed cap $b_0$ on $J$, the two-moment index has bounds
\[
\begin{array}{ll}
 \text{Construction time and peak words}&
 O\!\left(nR_H^{13}\,2^{23u+(\Delta+1)\rho}\right),\\
 \text{Worst-case time per query}& O((m+2)^5\,2^m).
\end{array}
\]
For the capped version the constants may depend on the fixed cap.
\end{proposition}
\begin{proof}
Sum~\eqref{eq:cut-final} over the index tree, and charge
$O(R_H Z)$ for dictionaries, address arithmetic and initialization
as in Section~\ref{sec:bill}. The setup bound includes a reserve
for a full question.

For each pair of groups we have $O(2^m)$ solver visits. At a
nontrivial visit use $O(m+2)$ operations to get the stored row.
There are $O(m+2)$ windows, each taking $O(m+2)$ elementary
operations for tree access, threshold lookup and the two exact
directions. Finding the two recursive arguments and reading
the numerical scores cost $O(m+2)$ more per visit.
All group pairs, the cut and the initial data retrieval together
therefore cost $O((m+2)^4 2^m)$ elementary operations, well within
the setup bound even after reserving workspace. The dictionary
depth is $O(m+2)$, also with $2(K+104H+4)$-bit words.
Correctness follows from the window invariant, the comparison
lemma, the band recovery and the cut formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:static}]
First use $m=m_*$. Put $K_m=\floor{H/m}+\floor{m/2}$ as in
Table~\ref{tab:schedules}. We have $m\ge2$, $u\le 2K_m$,
$\rho\le33\beta$ and
\[
 (\Delta+1)\rho
 \le 33\bigl(\floor{H/m}+2\beta\bigr)
 \le 264K_m .
\]
For the first inequality use
$\beta\floor{H/\beta^2}\le\floor{H/m}$, and for the
second $\beta\le4\floor{m/2}$. In particular the setup factor
beyond $n$ in Proposition~\ref{prop:two} is at most
$(R_H^8 2^{2K_m})^{160}$. Since $K_m=o(H)$ we have uniform
almost-linear setup. Apply~\eqref{eq:star} to the lookup bound.

For a fixed $d\ge1$ take $b_0=2^{\lid(640d)+2}$
and $m=\min(J,b_0)$. Eventually $m=b_0$. Now
$K_m/H\to1/b_0$ and $320d/b_0<1$. Thus the $d$th power
of the setup factor is at most $2^{H-1}\le n+1$ for all
sufficiently large $n$. Absorb the initial range in a constant.
The query bound is at most a constant depending only on $d$.
All indexes include the recovery of the prepared state described
next.
\end{proof}

For the regular choice $m=J$ the same argument gives uniform
almost-linear construction, a smaller explicit setup factor
asymptotically than for $m_*$, and $O(LJ^5)$ lookup.
For both growing choices and every fixed $d\ge1$ the $d$th
power of the query bound is $O_d(L^{d+1})$.

\section{Implementation on words}\label{sec:machine}

We detail the conversion to a deterministic RAM because both
constant-time comparison of identifiers and predictable costs on
previously unseen questions are important. No preprocessing is
shared between different input permutations.

\subsection{Uniform source programs}
Use a finite, first-order language with numbers and immutable pairs.
The available constructs are primitive operations, composition,
pairing the results of two expressions on the same argument, a
conditional, and calls. A function body may call itself. In a
call the key is the body together with the argument. The argument
contains any context that can affect the result. A projection,
a tag test, equality and arithmetic are primitive. The result of
each expression is a single handle, even for a whole tree or list.

Here are some details of the implementation.
\begin{itemize}
\item Encode the input in linked lists. Compute $H,N$ by doubling
until the power exceeds $n+1$. Use the same routine on smaller
inputs for iterated logarithms. Where needed, find the first
integer with square exceeding $H$ or $2H$ by successive trials.
For the star schedule iterate the length routine as in
Section~\ref{sec:wide}. For $b_0=2^z$ the fixed source code
computes $\min(J,2^z)$ by doubling $z$ times with clipping at
$J$. Powers used as widths come from doubling or halving.
All tuning takes $O(R_H)$ elementary operations, allowing fixed
code constants.
\item Fill a persistent binary array of width $N$ by $n$ single
writes. A read, including a reflected read using reversed offsets,
takes $O(R_H)$. A call for a version recursively obtains the next
shorter version and prepends one letter. This pays for one array
read per insertion, covered by Lemma~\ref{lem:history}. The key of
a version includes the reader and the two boundaries. The call
for the longest version prepares every one of these keys.
\item Use an encoding of a jump node by the pair of its mass and
its two children, with a numeric end marker at a leaf. A solver
call for construction takes the width, absolute starting offset,
jump tree, stride parameter and right history context. In
particular, no list of the ancestral calls, enclosing left profile
or original score offset is part of its key.
\item An index setup visits all cuts, forces the indicated
computations and returns zero. During lookup a call on the size
and saved permutation handle recovers the array and configuration.
The same cut computation and group and guide keys used on setup
give access to the results. In the batch variant, evaluate the
setup before the loop over the query list. Return a linked list
of answers and emit it in order.
\end{itemize}
Source numbers are capped at $1024(n+1)$. This covers all required
values. In particular widths and offsets are $O(N)$ and the
contest scores are at most $3N$. The tested squares are at most
$(H+1)^2\le 4N$ by induction on $H$. Rank digits use numbers up
to $N$ including carry, and a layer's boundary indices use at most
$2^{H+1}+1$. Large counts of calls, steps and labels are bounds
in the analysis. They are never computed as source numbers.

\head{Why repeated calls can be charged once}
Consider a complete finite evaluation with no reuse, treating
calls as entering their bodies, and a list containing all its call
keys. Determinism gives uniqueness of the value and size of any
such finite evaluation by induction. In particular no key repeats
strictly inside its own evaluation, since that would give a
strictly smaller evaluation for the same body and input.
Now execute with a dictionary of completed results, entering on a
miss and inserting on return. A hit skips an evaluation with the
same result. Starting empty, each key therefore incurs at most
one miss. If the list has length $z$ and the program has $p$
syntax nodes, execution visits at most $(z+1)p$ expression nodes.
Indeed one activation sees at most $p$ nodes outside its nested
activations. This bound counts the calls that hit too. Repetitions
in the charging list only make it larger.

On setup, even an activation skipped by a hit has had all the
keys inside its evaluation prepared. This follows inductively at
the time of insertion and remains true as entries are retained.
Thus for a question one can omit all these keys from the charging
list. This argument also permits using an auxiliary bound on a
subcomputation and paying for a list of shared keys once over
several such bounds. It explains the use of the label counts
without a dictionary supplied by an oracle.

\subsection{Two dictionaries and the word interpreter}
The concrete machine has two banks of append-only two-word
records and five word registers. A record number starts at one.
The first bank stores pairs. A number $x$ has handle $2x$ and
a pair in record $p$ has handle $2p-1$. The dictionary of pairs
maps two child handles to the record number. On a miss, append
one record and store its number. By induction on construction,
each handle has a unique interpretation and equal values have
identical handles. Thus one word comparison suffices for structural
equality. The call dictionary maps a body identifier and argument
handle to the result handle plus one. Zero denotes absence in
both dictionaries. Give structurally equal bodies the same
identifier by their first position in the fixed program listing,
using a common listing for setup and lookup. This naming is part
of generating the fixed code.

The second bank implements both dictionaries, with disjoint roots.
Each record there also has a row of $B$ words. Traverse a key
$(x,y)$ for $2\delta$ levels, at each step taking column
$x\bmod B$ and replacing $(x,y)$ by $(y,\floor{x/B})$.
This consumes all digits since $B^\delta\ge 2^w$.
A missing record reads as zero. The payload is in the first
fixed field at the final level. To insert, descend with the same
rule, allocate the payload record, then work back up installing
child links and allocating missing rows. Different children of a
record have disjoint descendants. An update changes just the
selected key since the new records are fresh and each step writes
only the selected column. A lookup or insertion takes
$O(\delta)$ word operations, excluding initialization of rows
which is charged separately.

The five registers keep the two dictionary roots, numeric cap,
input size and saved permutation handle. The machine reads the
size, computes $e$, $B$ and $2\delta$ by bit-length loops, doubling
and division using the word width, and configures the empty second
bank. For the fixed cap on $J$ the digit-width code computes
$\min(x,2^j)$ recursively, starting at $(J,z)$. Return $x$ if
$x\le1$, or one for $j=0$ and positive $x$. Otherwise recurse
on $(\ceil{x/2},j-1)$, double and clip at $x$. Even when the cap
is very large this stops within $O(R_H)$ steps of the routine
and uses only small literals. The machine reads the query count, permutation and queries, interning
the pairs for their encodings. A question on the prepared state
just reads four words and constructs the corresponding singleton
input using the retained handles.

Each instruction is a node of a fixed expression tree with
constant-time access to its operands in the code. A local stack
holds words and a control stack holds frames of at most four
words. Entering an operation schedules its operands. Returning
from an operand runs a primitive or continues to the next operand.
A binding saves a local at a fixed stack offset and drops it on
return. A scope changes the recursion address, and a recursive
call enters that address. Tests enter only the chosen branch.
Each transition accesses constantly many words. Evaluating $j$
instruction nodes takes exactly $2j-1$ transitions, counting one
entry per node and one return to its parent for each nonroot node.

Compile a source operation by decoding or constructing handles,
a sequence by a binding, a fork by two evaluations and interning
a pair, a test by testing the numeric result, and a call by the
dictionary code around the translated body. Induction on execution
gives the same results, with each source node paying for constantly
many dictionary traversals. More explicitly, let
\[
 \Gamma(i)=1024(\delta+1)i.
\]
The instruction-node bound for $i$ executed source nodes is
$\Gamma(i)$ before input and output. An individual directory
walk with $2\delta$ digits uses at most $56(2\delta+1)$ nodes.
The factor $1024$ covers the probes, insertions and fixed
instructions surrounding one source node. Including conversions,
the bounds are $\Gamma(40(n+1)+i)$ for a batch,
$\Gamma(20(n+1)+i+1)$ for setup and $\Gamma(20+i)$ for
one question. In these bounds $i$ refers to the corresponding
source run. The detailed counts follow the instruction trees
in the accompanying proof.

\subsection{Space, recovery and addressability}
Let $M_0$ be the mass of the fixed word code, counting eight units
per instruction plus the values of literals and slot indices.
Count both programs of an index. For a cold run of $j$ transitions
the charge for time and the bound on peak words are
\begin{equation}\label{eq:cpu}
 M_0+(32+B)(n+1+j).
\end{equation}
For an index let $t_q$ be the proved upper bound on executed source
nodes of a question, namely one plus the call bound, multiplied by
the question program's syntax size. Use
$r=2\Gamma(20+t_q)-1$ for the question reserve. Charge setup
\eqref{eq:cpu} with $j$ replaced by $j+r$. This reserves the
workspace before any question is supplied. Neither the reserve
nor the call bounds are inputs. The charge for a question of $i$
transitions, including restoration, is $32(1+i)\le32(1+r)$.

Save the two bank sizes, row width, digit count, column register,
edit stack pointer and five general registers, eleven words in all.
Each row write logs its row, column and old word. On return, keep
the answer and undo the writes in reverse order to the saved log
pointer. There is at most one edit per transition. The two fixed
fields of all old records were immutable. Reset the two allocation
frontiers, the settings and registers. This restores the prepared
state exactly, since both control stacks are empty at halt and the
question input has been consumed. New records on a future question
have both fields written at allocation and their rows start at
zero again.

For the space bound count the whole input, code, fixed registers
and cursors, two words per record, the auxiliary rows, three words
per logged edit, one per local and output, and four per control
frame. A transition increases the space excluding rows by at most
eight words and adds at most one row. Every nonzero row entry
and logged edit lies inside the allocated rectangle of rows.
In particular the zero-based address of column $i$ in row $p$ is
$(p-1)B+i$, less than the charged row volume. These counts fit
\eqref{eq:cpu} throughout execution. The bound on added words
during a question is $O((1+B)(1+i))$, within the initialized
reserve.

We use initially zero memory and charge even for zeroing all the
rows in the bound. For an ordinary RAM with arbitrary initial
contents the zero convention can also be implemented at constant
cost per access. Keep a dense list of initialized addresses and
a candidate inverse index per address, initially with list length
zero. Validate an index by checking its range and the address at
that list position. On a first write append the address and set
the inverse index. This uses linear space, and a saved list length
suffices to drop new entries after undo. A constant number of
additional address bits covers separate arrays in this simulation.

\head{Fitting everything in a word}
Here are details to exclude a circular choice of width. Write
$v=n+1$ and let $t$ bound executed source nodes for a cold batch
or setup plus one question, using the same reserve computation
as above. The source estimates with the digit radix included give
\[
 (20v+t)HB\le C v F,
\]
where $F$ is the factor multiplying $n$ in
Table~\ref{tab:schedules}, Proposition~\ref{prop:swift} or
Proposition~\ref{prop:two}, as applicable. The constant $C$ is
independent of $w$.

For all ordinary settings $F\le 2^{64}v$. To see this, each
of their exponents including the power of $R_H$ is bounded above by
\[
 9L+\max\{2\floor{\sqrt H},2\floor{H/m'}\}.
\]
Here $m'=m$ in the wide settings and $m'=J$ otherwise.
Use $R_H\le 2^L$, $m'\le J\le L$, and
$\floor{\sqrt{2H}}\le 2\floor{\sqrt H}$.
Now $36L\le 2^L+180\le 2H+182$, where the first inequality
follows by checking $L\le6$ and then doubling.
Also $4\floor{H/m'}\le H+24$. This is immediate for $m'\ge4$,
and if $m'<4$ then $m'=J$. For $J=3$ use $H\le62$, while $J\le2$ gives $H\le6$.
Finally $4\sqrt H\le H+4$. The displayed exponent is at most
$H+63$, as required. For the acceleration
$7u\le 10+4K_m$, so its factor is at most $2^{10}$ times the
square of the ordinary wide factor and hence at most $2^{138}v^2$.

For these programs $(20v+t)B\le C'v^3$ for an absolute constant
$C'$. The total word budget including code, the largest possible
source multiplication before capping, and the doubled encodings
of all handles are together bounded by
\[
 (w+1)S v^3
\]
for an absolute $S$. Indeed the multiplication takes at most
$(1024v)^2$ as its result, each source node adds at most one
pair, and $j+r$ in the setup charge is bounded by
$2\cdot1024(w+1)(64v+t)$, since $\delta\le w$. The same bound
holds for a cold batch. It suffices to take
$S=M_0+M_1+2000000+301000C'$, where $M_1$ counts source syntax
nodes plus source literals by value. Here one can use
$(32+B)(v+2\cdot1024(w+1)(64v+t))\le
300000(w+1)(20v+t)B$ for $B\ge2$.

Take $K=\lid(S)$ and $w=2(K+2H+4)$. We have
$w+1\le2^{K+H+4}$ and $Sv^3<2^{K+3H+4}$, so the budget is
strictly less than $2^w$.

For Proposition~\ref{prop:two}, first bound the new exponent.
We have $\mu\rho\le 32H+\mu\le33H$ and $\Delta\le\mu$,
so $(\Delta+1)\rho\le66H$. Since $u,L\le H+1$, this gives
\[
 F\le 2^{13L+23u+66H}\le 2^{36+102H}.
\]
Consequently we can use $(20v+t)B\le C'2^{102H}v^2$
with $C'=2^{36}C$. Form $S$ by the same formula as before,
take $K=\lid(S)$ and let $w=2(K+104H+4)$. The corresponding
total budget is at most
$(w+1)S2^{102H}v^2<2^w$, since $w+1\le2^{w/2}$ and
$S2^{102H}v^2<2^{w/2}$.

In all cases arithmetic, addresses, stack offsets and code
pointers fit at every step, with $w=O(H)$. For orientation,
the supplied programs have $K=121$ for the batch and ordinary
schedules, $K=203$ in Proposition~\ref{prop:swift}, $K=109$
in the growing schedules of Proposition~\ref{prop:two} and
$K=111$ for those of Proposition~\ref{prop:report}.
These are conservative constants.

\section{Formalization and scope}\label{sec:lean}

\head{Statements}
The Lean development uses Lean 4.37.0 and its standard library.
The statement file \file{Challenge.lean} defines the input,
output, machine and accounting independently of the construction.
The proof is rooted at \file{Solution.lean}. In namespace
\file{RangeLIS} the eight comparison targets are as follows.
\begin{itemize}
\item \file{range_lis} proves Theorem~\ref{thm:batch}, with an
explicit bound using the square root in the exponent.
The separate \file{range_lis_space} uses the same time bound
and proves the peak space guarantee of Proposition~\ref{prop:space}.
\item \file{static_range_lis} proves the four rows of
Table~\ref{tab:schedules}, including the reserve and recovery law.
\item \file{accelerated_range_lis} proves the regular and star
bounds of Proposition~\ref{prop:swift}. For each natural $d$ it bounds the $d$th powers of setup and
question costs by $D_d(n+1)^{d+1}$ and $D_d(H+2)^{d+1}$.
\item \file{packet_range_lis} gives the explicit two-moment
bounds of Proposition~\ref{prop:two} for both growing settings,
including the uniform row of Theorem~\ref{thm:static} with the
integer iteration $\sigma$. It also proves the query charge is
$o(H)$, and that its $d$th power is at most $D_d(L+2)^{d+1}$.
\item \file{constant_range_lis} gives the second row of
Theorem~\ref{thm:static}. The $d$th power of preparation cost
is at most $D_d(n+1)^{d+1}$ and the query charge is at most
a constant $C_d$.
\item \file{reporting_range_lis} and \file{output_linear_range_lis}
prove the corresponding two results for the reporting programs
of Proposition~\ref{prop:report}. The bounds on the query
reserve apply before the additional expansion charge.
\end{itemize}
Only the constant-time and output-linear variants put $d$ before
the programs, word-width offset and query reserve. In every case
the programs are closed expressions chosen before the instance. Halting is required and the
bounds apply to every halting run. The output predicate
\file{Exact} requires a sublist attaining the result and an upper
bound for every admissible sublist. The list of points uses the
original indices, starting at one. The implementation uses site
index $i=t-1$ to address the jump at $t$. The predicate
\file{Reports} additionally requires that the emitted values
are exactly the values of an attaining sublist in order. The
machine's output stack has the latest word on top.

\head{Proof structure}
The development proves the score recurrences from the sublist
specification. The local correctness proofs build finite evaluation
trees with bounds on the lists of call keys, as described in
Section~\ref{sec:machine}. They include the calls used to populate
the tables. Tree size, arithmetic fit and cost bounds are proved
with integer inequalities. The word translation simulates these
evaluations with a representation invariant relating values,
records and directories. The machine theorems use iteration of
a deterministic single-step function. Safety quantifies over
every prefix of the run, including both stacks, valid code
pointers, row addresses and log entries. The verification guide
gives the module correspondence and replay commands.

\head{Independent checks}
An implementation of the basic guides was compared with a direct algorithm
on all $56\,553\,235$ choices of a permutation and a legal rectangle
through $n=8$, including $16\,202\,212$ empty intersections.
The direct algorithm filters in index order, then computes the
best length ending at each retained letter by scanning all
earlier smaller letters. The tests also cover overlapping
rectangles, thin rectangles and sizes around powers of two.
A separate implementation of the two-moment method, also tested with
chain recovery, passed
all $4\,298\,515$ cases through $n=7$. Additional interpreters run exported source and word programs
on smaller cases. These experiments check the interpretation of
the problem and the implementations. The proofs do not use the
test outputs.

\head{Scope}
The six length results concern programs that return only lengths. Their cost bounds
are independent of the answer length. The examples in
Appendix~\ref{sec:obstacles} are outside the Lean statements.
The proofs use the unit jumps and the loss of at most one point
when a floor moves by one. They give no corresponding weighted or
colored guarantee. Nor do they handle updates of the permutation.
The constants in the implementation are large. Deterministic
$n\log^{O(1)} n$ construction with polylogarithmic query time
would be a further improvement.

\section{Recovering a chain}\label{sec:report}
Suppose we want the points of an optimal chain as well as its
length. The group interface of Section~\ref{sec:blocks} is
particularly useful here. It identifies two groups that contain
all the needed information about the chosen chain. We can keep
different chains for identical score profiles without multiplying
the number of guides.

\begin{proposition}\label{prop:report}
With the construction time and peak space of
Proposition~\ref{prop:two}, a static index returns the length
$\ell$ and emits the values of one optimal chain in order in
$O((m+2)^5 2^m+\ell)$ worst-case time. In particular the two
settings in Theorem~\ref{thm:static} give $O(\log^* n+\ell)$
and $O_d(1+\ell)$ time respectively.
\end{proposition}

\begin{proof}
\head{A string at every cap}
Build auxiliary versions of both histories. The right side
uses reflected letters as before. Alongside each uncontinued
envelope $f$ store a tree with one conceptual leaf for each cap
$t=1,\ldots,N$. It represents an attaining string of length $f(t)$
from the indicated word, with letters above the band's lower
bound and at most $t$. Cap zero always gives the empty string.
The guide computation continues to use only unadorned jump
trees.

Represent a string by zero for empty, a positive letter, or
a pair of two nonempty strings. Concatenation tests for emptiness
and takes at most one new pair. Store a string as a prefix at
each node of the cap tree, including its leaves. Read all
prefixes down a path in root-to-leaf order. To descend through
a node during modification, copy its children and concatenate
its prefix in front of each child's prefix. This leaves all
represented strings unchanged. The empty tree shares both
children at each height.

We need only a splice at a given cap, keeping a prefix of the
leaves of one tree and the rest of another. Follow the boundary
path, promoting prefixes as above and making new parents with
empty prefixes. Below each off-path child keep the old body.
A splice creates $O(R_H)$ nodes. To merge first-letter bands,
find by bisection the first cap at which the higher band wins
strictly, or use the end of the tree if none exists. The
single-crossing property from Section~\ref{sec:profiles} makes
this a suffix. The $O(R_H)$ comparisons cost $O(R_H^2)$ elementary
operations with ordinary prefix sums. Keep the higher band's
strings exactly on that suffix. Since the lengths there equal
the new scores, the invariant is preserved even on long plateaus
between jumps.

To prepend $z$ as in~\eqref{eq:start}, gather above $z$.
Keep this tree for caps below $z$, where its strings are already
empty. For caps at least $z$ take the same tree with a single $z$
prepended at its root. The old strings have letters strictly above
$z$ in the old word. The splice therefore gives legal chains of
the required lengths. Replace the outer leaf for $z$ and update
its ancestors. Unmodified strings are still subsequences of the
new word.

\head{Making the paths short}
At every new internal cap node tabulate all descents through
$u$ levels or to leaves, whichever comes first. For each of at
most $Z$ choices store the destination body with the concatenated
prefixes along the path, excluding the starting node's prefix
and including the destination's. The key uses the child pair,
the two widths and the aligned offset. Thus changing only the
starting prefix preserves the table. It takes $O(R_H Z)$ work
to construct a table by independent descents. Read a cap by
taking these steps in succession and concatenating the returned
strings, accounting for the root prefix once. This takes
$O(1+\floor{H/u})$ operations.

One merge including all new tables now costs $O(R_H^2 Z)$.
The outer tree at a cut of length $D=R-P$ has $O((D+1)R_H)$ newly
constructed nodes over all versions, since each change replaces
only a root-to-leaf path. At each new outer node prepare the same
at most $Z$ first-letter groups as in the unadorned index.
For each choice save the descendant and gather the suffix of
starts belonging to that group within the node. This uses
$O(R_H)$ merges per choice. Charging also the ordinary gathers
on insertion and the empty versions gives
$O((D+1)R_H^4 Z^2)$ extra elementary operations at the cut.
Even the more conservative allowance $O((D+1)R_H^5 Z^2)$ in
the formal proof fits~\eqref{eq:cut-final}. This count uses no
sharing between equal-score trees with different strings.

\head{An attaining split}
For a pair of groups write $f,g$ for their original uncontinued
profiles. Let $k$ be their optimum. If $f(b)=k$ take $t=b$.
Otherwise $g(N-a_0)>0$ by monotonicity, so the right group's
recovered profile with parameters $(r',y')$ is available.
Test $g(N-a_0)=k$ using the continued score minus $y'$.
If equal, take $t=a_0$. Both endpoint choices are valid since
$g(N-b)=f(a_0)=0$.

In the remaining case take the winning site $t$ in the solver
against $(r',y')$. Indeed some optimal split has both scores
positive. Move it back to the last left jump as in
Lemma~\ref{lem:decode}. This shows that the winning score with
bonus is at least $k+N+y'$. A site at most $a_0$ cannot score
this much. For $t>N-y'$ the continued right score is $N-t$,
so even with bonus the decoded score is at most $f(N-y')\le f(b)$
by the unit slope bound. Hence $a_0<t\le N-y'\le b$.
At this site subtracting $N+y'$ yields at most $f(t)+g(N-t)$
by Lemma~\ref{lem:restore}. Thus $t$ attains $k$.

Read both original strings at caps $t$ and $N-t$, including
in the endpoint cases. The right string comes from the actual
query row even if the recovered row was earlier. Keep both handles
with the larger score at every maximum, breaking ties arbitrarily.
The extra search and reads cost at most a constant multiple of the
length-query bound. For instance, in Section~\ref{sec:example}
the all-left string $(1,5,8)$ is as good as the mixed choice
$(1,5,7)$.

\head{Expansion and charge}
Emit the left string in order, then visit the right string
backwards and emit $N+1-z$ at a letter $z$. This gives a legal
chain by~\eqref{eq:split}. These are direct record reads with a
stack, with no dictionary calls. Expanding a nonempty string
of length $j$ visits exactly $2j-1$ nodes since both children
of every internal node are nonempty. Sharing does not alter this
count of visits. An empty string takes one visit. An inverse array,
if desired, translates values to indices in constant time each
after one linear pass over the permutation.

In the word program allow $192(\ell+1)$ additional instruction
nodes, covering $40$ per visit and the fixed work of decoding
the result. Thus the question takes at most $r+384(\ell+1)$
transitions with the length-independent reserve $r$ computed
for this program as in Section~\ref{sec:machine}. Charge setup
with $384(n+1)$ further reserved transitions, which fit the
same address estimate since $\Gamma(n+1)\ge192(n+1)$ and
$21(n+1)+21\le64(n+1)$. The output is retained by the caller
before restoration. There is no charge proportional to any
previous answer.
\end{proof}

\section{A smaller workspace for offline queries}\label{sec:slabs}
There is an asymmetry in the cost at a cut. The right history
serves every guide on the left. If the left side is short, we
can afford to rebuild that history from scratch many times.

\begin{proposition}\label{prop:space}
The offline length problem admits the total time of
Theorem~\ref{thm:batch} using $O(n\log^3 n)$ peak words,
including the input and the answers.
\end{proposition}

\begin{proof}
Write $s=\floor{\sqrt{2H}}$, $v=n+1$, $F=R_H^8 2^s$ and put
\[
 h=\max\{\min\{H,2\},H-(s+1+5L)\},\qquad
 D=2^h,\qquad P=2^{H-h}.
\]
Thus $PD=N=2^H$. We will use
\begin{equation}\label{eq:slab-cost}
 D F=O(vR_H^3),\qquad P R_H^3=O(F).
\end{equation}
If $h>2$, use $D2^s R_H^5\le 2^H$ by $R_H\le2^L$.
If $h\le2$, use $D\le4$ and $F\le2^{64}v$ from
Section~\ref{sec:machine}. The second estimate follows from
$P\le 2^{s+1}(2^L)^5$ and $2^L\le 2R_H$.

\head{One job}
A job contains one to $D$ questions with left index $l$ in
a common slab $(u,u+D]$, where $u$ is a multiple of $D$.
Use the batch setting. From the original input construct
the ordinary tree of cuts just for this slab, padded as before,
and one additional cut with left side $(u,\min\{u+D,n\}]$ and
right side $(\min\{u+D,n\},n]$. If $r<u+D$, use the tree.
Otherwise the additional cut applies, even at $r=u+D$,
where the queried right prefix is empty. The bound $l\le n$
ensures that $u<n$, and $D$ divides $N$ so $u+D\le N$.
All value trees still have height $H$. The split and decoding
proofs apply unchanged.

For the ordinary tree use the first estimate in~\eqref{eq:units}
with $D$ leaves, retaining $H$ as an upper bound on the depth.
At the additional cut only the right history can have more than
$D$ insertions. It costs $O(vR_H^2)$ elementary operations by the
persistent history construction. All the guides, probes, tests and
storage of left roots are charged to the left history and its
labels. In particular building one guide uses access to specified
rows in the right history, with no loop through those rows.
The left costs therefore fit the same bound as the tree of $D$
positions. Initializing the input representation takes
$O(vR_H^2)$ elementary operations or less.
Charging the binary dictionary and at most $D$ independent
lookups, a cold job costs
\[
 O\bigl(vR_H^3+D F\bigr)=O(vR_H^3)
\]
in time and words. Discard its entire workspace on return.

\head{Dispatch}
Use the same worker on a tape with no questions to obtain $D$.
It computes bit lengths by division, the integer square root by
successive tests and the power of two by repeated doubling.
On a nonempty job it repeats this calculation and obtains $u$
from the first left index. No scale parameter is supplied as advice.

For each $i=0,\ldots,\floor{n/D}$, scan the original list,
taking the questions with $\floor{(l-1)/D}=i$. Keep their
original array positions. Cut the resulting buffer into consecutive
chunks of size $D$ and one shorter chunk if needed. Each nonempty
chunk is a job. Store the returned answers at the saved positions.
Every position occurs once, even when questions coincide.
There are at most $P$ scans, since $n<N$. With $q_i$ entries
accepted on scan $i$, the number of jobs is at most
$\sum_i(q_i/D+1)\le 2P$. This bound includes batches in which
all the left endpoints coincide.

\head{Accounting}
The formal controller in \file{SweepLaw} charges $256v$ for
each scan and adds $256v$ to the word charge of every worker call,
including the first. To implement the scan, read four words, test
the slab by subtraction, division and comparison, and conditionally
append five words. Keep a count of accepted entries and iterate in
steps of $D$ with a final truncated length. For a call, copy
$n$ and the count, the permutation, and four words per accepted
question. Read the output stack backwards against the saved
positions, writing one word per result. With array cursors, each
scan entry, copied word or result needs fewer than a dozen word
operations, with at most $5n+2$ words copied per call.
The original input, one five-word-per-entry buffer, one tape,
the answer array and the loop variables fit within $256v$
additional words. Use the same array bounds throughout, initializing
and reading the answer array in linear time. The list of calls and
their charges in the specification describes the execution, with
no need to retain old workspaces or even to sum the charges at run
time. The extra words fit the address bound of
Section~\ref{sec:machine} by using $40v+t$ for the cold execution
and $64v+t$ for the address estimate. The worker has $K=187$.
The maximum charge of a single call covers peak space, and the sum
including the scans is $O(PvR_H^3)=O(vF)$ by~\eqref{eq:slab-cost}.
\end{proof}

\appendix
\section{Three costs of explicit enumeration}\label{sec:obstacles}
The following examples explain three pitfalls in trying to tabulate
the product at a cut. They concern particular representations.
They are independent of the formal upper bounds.

\head{Quadratically many right restrictions}
Concatenate the following increasing blocks on $7p$ letters, in
the order shown.
\[
 (5p,7p],\quad (2p,3p],\quad (4p,5p],\quad (0,2p],\quad (3p,4p].
\]
Use the prefix of length $6p+x$ and upper cap $6p+j$, for
$0\le x,j\le p$. As the lower cutoff $t$ varies from $0$ to $3p$,
the best length in the right part is
\[
 \max\{p+j,\ p+\min(p,3p-t),\ x+\max(0,2p-t)\}.
\]
The first block stands alone. The second can use the entire third
block, which is at least as long as the available part of the
fifth. The fourth can use the $x$ available letters of the fifth.
This exhausts the possible best starts. The drops occur at
$1,\ldots,x$ and at $2p+1,\ldots,3p-j$. Thus $(p+1)^2$
distinct jump restrictions occur even on this common band.
For powers of two $p\ge2$ one may put $8p$ larger letters on the
left, making $8p$ the root cut. The drops determine distinct
restrictions of the continued reflected profiles on one aligned
band of width $4p$.

\head{Many adjacent winners at a single cut}
Let $p\ge2$ be a power of two and put $q=p^2$. In increasing order
of value, take $q-p$ filler letters, then a block $B_j$ of
$p-j+1$ letters followed by one letter $L_j$ for each
$j=1,\dots,p$, and finally three blocks $M,T,Z$ of $q$ letters
each. Within every block keep increasing order. The permutation is
\[
 Z,\ M,\ T,\ \text{fillers},\ L_1,\ldots,L_p
 \ \mid\ B_p,\ldots,B_1 .
\]
Its length is $4q+p(p+1)/2$ and the indicated root cut is $4q$.

For $k=1,\ldots,q$ take the left suffix starting on the last $k$
letters of $M$, with lower floor zero. Consider its full left
profile, before grouping. It is the maximum of the profiles of
two increasing runs, the first consisting of those $k$ letters and
$T$, the second of the fillers and the $L_j$. All first-run letters
exceed the second-run letters. Thus its jumps are at the fillers,
the $L_j$ and the last $k$ letters of $T$. Let $u$ be the first
of those $k$ letters of $T$.

Extend the right prefix by $h$ whole blocks for $0\le h\le p$,
and put $j=p-h$. Both caps $u-1$ and $u$ include all these right
letters. As the split increases, the right length drops at the
first letter of each included block. Indeed one can use only
one block, and in increasing order of value the available blocks
have sizes $h,h-1,\ldots,1$. Losing the first letter of the
largest makes it tie the next block until that next block also
loses a letter.

For cap $u-1$ the first maximum among legal splits is at
$v=L_j$ if $j>0$ and the last filler otherwise. There the two
scores sum to $q$, earlier splits give less, and every subsequent
$L_i$ trades one right drop for one left jump. At cap $u$ the
unique best legal split is $u$, with sum $q+1$. Both indicated
splits are left jumps. The bonus in~\eqref{eq:contest} preserves
the first maximum in each case and sites beyond the cap cannot
move it earlier, by the bound in Lemma~\ref{lem:decode}.
The two caps are consecutive. Varying $k,h$ therefore produces
$q(p+1)=\Omega(n^{3/2})$ distinct adjacent pairs $(v,u)$.
Even listing only these adjacencies over all versions could
consume the entire time one is trying to improve.

\head{Quadratically many thresholds at one boundary}
As a final example consider storing, for each row, the smallest
cap $b$ for which the winner is in the upper half of a particular
site interval. Even if an entry is stored only when this cap
changes, there can be a quadratic number of entries at one cut
and one boundary, over the different left versions.

Let $p\ge2$ be a power of two, $n=5p-1$ and $N=8p$. Write $z=2p+1$
and $T_i=3p+i$ for $1\le i\le p$. Put the unused letters in increasing
order at the very beginning. The permutation is
\[
 \text{unused},\ T_1,\ldots,T_p,\ z
 \ \mid\ z+1,\ldots,3p .
\]
The indicated root cut is at $4p$. Use floor zero and $u=1$.
The band $(2p,4p]$ is a right sibling on the path to the first
letter. For each $1\le i<p$ start the left suffix at $T_i$.
Its profile for this band has jumps at $z,T_{i+1},\ldots,T_p$,
since a chain in the left suffix chooses between the increasing
run and the singleton $z$.

Take the aligned site interval $(2p,4p]$ with midpoint $3p$.
For $0\le x<p-i$ the first cap giving an upper-half winner is
\[
 b=3p+i+x+1 .
\]
Indeed, all right letters exceed $z$ and are below every $T_j$.
Until the first high jump fits under the cap, $z$ wins. This also
holds for $b<z$, by the continuation and the tie rule. Thereafter
the split at $z$ gives $1+x$, while the split at $T_j\le b$,
$j>i$, gives $j-i+1$. The upper half needs a strict victory.
Later jumps above the cap cannot improve on the value there.
This proves the formula. The pairs $(x,b)$ are distinct and number
$p(p-1)/2$. Even omitting the initial row of each version leaves
$(p-1)(p-2)/2$ changes. The formula itself compresses this example,
so the count applies only to explicit enumeration.

\end{document}